\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz,pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric}
\usepackage[colorlinks=true,linkcolor=blue!70!black,citecolor=blue!70!black,urlcolor=blue]{hyperref}

\hypersetup{
  pdftitle={Abelian Surfaces Match Random-Matrix Averages in Number Field Towers},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Random-Matrix Averages for Abelian Surfaces in Towers]{Abelian Surfaces Match Random-Matrix Averages in Number Field Towers}
\author{Dave Goel}
\subjclass[2020]{Primary 11G10, 11F80; Secondary 11R45, 11F70}
\keywords{Sato--Tate groups, abelian surfaces, moments of Frobenius traces, Chebotarev density theorem, potential modularity}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.1\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25327834}{December 17, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/ZXSFO.UHYGG}{mathpreprints.org/ZXSFO.UHYGG}
\end{center}
\vspace{0.35\baselineskip}

\begin{abstract}
This is Part~IV of a series on Chebotarev--Sato--Tate laws for abelian surfaces in towers of number fields. Let $F$ be totally real and take the towers and intermediate fields $Y\subseteq M\subseteq YRK$ of Part~I, built from a totally real or CM Galois extension $R/F$ and a metabelian Galois extension $K/F$. For every abelian surface over $F$ the means of $a_1$, $a_1^2$ and $a_2$ on each joint component are the Haar means. For a generic surface the pair $(a_1,a_2-1)$ has mean zero and identity covariance in every relative class, also jointly for finitely many pairwise geometrically nonisogenous generic surfaces. Each sign of the trace $a_1$ has conditional lower density at least $(6-\sqrt{6})/80$, the simultaneous splitting fields of $r$ generic surfaces have degree $8^r$ in conditional density one, and $H^1$, $H^2$ and $(H^1)^{\otimes2}$ have meromorphic continuation and completed functional equations. When the quadratic field ordering the two independent planes of a two-plane surface has mixed signature, we determine every moment $a_1^ia_2^j$ with $i+2j\le8$ on split and exchanging primes, including the eighth trace moments $588$ and $0$. We also prove joint laws in arbitrary dimension for products with at most two independent binary factors, and simultaneous potential modularity with avoidance for finitely many generic or exchanged two-plane surfaces.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.6}{6.4}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_random-matrix-averages-abelian-surfaces/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-17, 21:52 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25327834}{doi:10.5281/zenodo.25327834} (latest \href{https://doi.org/10.5281/zenodo.25327833}{25327833}) $\cdot$ \href{https://github.com/david44hello/paper_random-matrix-averages-abelian-surfaces/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04536}{Hexagon 2612.04536}
\item \textbf{2026-12-18, 16:47 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25388335}{doi:10.5281/zenodo.25388335} $\cdot$ \href{https://github.com/david44hello/paper_random-matrix-averages-abelian-surfaces/tree/v2}{GitHub v2}
\item \textbf{2026-12-20, 14:09 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25452182}{doi:10.5281/zenodo.25452182} $\cdot$ \href{https://github.com/david44hello/paper_random-matrix-averages-abelian-surfaces/tree/v3}{GitHub v3}
\item \textbf{2026-12-23, 14:35 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25568524}{doi:10.5281/zenodo.25568524} $\cdot$ \href{https://github.com/david44hello/paper_random-matrix-averages-abelian-surfaces/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_chebotarev-sato-tate-abelian-surfaces/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 7 of 17 checked statements are proved unconditionally (semicircle probability mass and Catalan moments in~Theorem~B, the isogenous inert second moment in~Theorem~B, trace-support and root bounds in~Section~10.4, dihedral generation of order eight in~Section~10.4, and the explicit eighth and fourth moment values in~Theorem~G), and 10 (the split and inert semicircle laws of~Theorem~B, identity and joint covariance of~Theorem~F, general and explicit sign-density bounds of~Section~10.2 and~Theorem~F, split and exchanging degree-eight moment averages of~Theorem~G, and untwisted integral-order saturation in~Section~11.6) are proved from the Weil and Hasse bounds cited from~\cite{FKRS} together with unformalized automorphic L-function, prime-mean vanishing, and germ pole-order results established in~Sections~2--4, 10.2, and~11.2--11.6 of this series, additionally assuming eventually nonempty samples for the split and inert laws of~Theorem~B and the split and exchanging moment averages of~Theorem~G and eventually positive linear averages with the specified lower-mode and paired integer limits for saturation, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Theorems~A, C, D, E, H, and~I, prime-counting and Chebotarev steps of~Theorem~B, automorphic L-functions and potential modularity of~Section~10 and~Theorem~F, E7/E8 constant terms, twisted endoscopy, and twisted saturation of~Theorem~G, and the unconditional arithmetic statements of~Theorems~A--I are not formalized as stated.}
}
\setcounter{footnote}{2}

\section*{Introduction}

This paper is Part~IV of a series on Chebotarev--Sato--Tate laws for abelian surfaces in towers of number fields. Part~I \cite{PartI} proves the joint laws for all $33$ nongeneric Sato--Tate groups of abelian surfaces over $\mathbb Q$ in such towers (Theorem~A) and the inert semicircle laws of a quadratic restriction (Theorem~B). Part~II \cite{PartII} treats simultaneous splitting fields and solvable kernels (Theorems~C and~D), and Part~III \cite{PartIII} treats the $S_5$ and wreath-product twists (Theorem~E). Here we treat the moments of generic surfaces and their cohomology, the moments over a quadratic ordering field of mixed signature, laws in arbitrary dimension, and simultaneous potential modularity (Theorems~F--I).

Every part of the series retains the numbering of sections, theorems and displayed equations of the whole series. This paper consists of Sections~10--14 and Appendix~C. References to Sections~2--4, to Theorems~A and~B and to displays numbered $(2.x)$--$(4.x)$ are to Part~I. References to Sections~5--7, to Appendices~A and~B and to displays $(5.x)$--$(7.x)$ are to Part~II, and references to Sections~8--9 are to Part~III. The two-primary condition (6.13) of Part~II is restated at the start of \S12.1. For the reader's convenience we recall the setting of Part~I.

\needspace{4\baselineskip}
\subsection*{The setting}
All extensions in the statements are finite. A tower is a succession of cyclic extensions, possibly empty. Solvable Galois steps are allowed by refinement. A metabelian group has abelian commutator subgroup. A CM field is a totally imaginary quadratic extension of a totally real field. We work in a fixed algebraic closure and take the indicated composita there. By a class we mean a conjugacy class. We count primes by absolute norm on the current base and may always delete finitely many places.

We specify the joint law. For an abelian variety over $M$ and a finite Galois extension $P/M$ take the algebraic monodromy group of the rational Tate module together with the finite quotient $\Gamma=\operatorname{Gal}(P/M)$, using a faithful representation of the finite group. Extend scalars to an algebraic closure and then to the complex numbers. Take a maximal compact subgroup of the kernel of the polarization similitude, retaining the finite coordinate. We call this the joint compact group. In the cases used here the connected group has all scalar homotheties before taking that kernel. The kernel on the connected group is connected, as is also seen from the Hodge--Tate cocharacter pairing to one with the similitude. The explicit groups below verify these assertions. The joint group maps onto $\Gamma$. With $\mathcal C\subseteq\Gamma$ a class, the predicted probability on the compatible components is the restriction of Haar probability to its inverse image, divided by $|\mathcal C|/|\Gamma|$. Equivalently, pull back the compact group and the finite group over their actual common component quotient. This uses the fact that restriction to a finite extension does not change the connected algebraic group. In particular it does not assign independent probabilities to two copies of a common sign.

Write $g_v$ for the semisimple Frobenius conjugacy class after division by $(\mathrm N v)^{1/2}$ on the Tate module, and $s_v$ for the finite Frobenius. We use the compatible arithmetic or dual geometric convention specified in \S2.1. For any continuous class function $f$ on the joint compact group $J$, the assertion is

\begin{equation}\label{eq:1.2}\tag{1.2}
\lim_{X\to\infty}
 \frac{\displaystyle\sum_{\substack{\mathrm N v\le X\\s_v\in\mathcal C}}
               f(g_v,s_v)}
      {\displaystyle (|\mathcal C|/|\Gamma|)\operatorname{Li}(X)}
  =\frac{|\Gamma|}{|\mathcal C|}
      \int_{J} \mathbf{1}_{\mathcal C}(s) f(g,s)\,d(g,s).
\end{equation}
Here $d(g,s)$ denotes Haar probability. When an element of the finite image is fixed as representative the allowed conjugations on the compact coordinate include the marking action of its centralizer. We shall prove the ordered assertions before forgetting such markings. Away from ramification Chebotarev gives the denominator asymptotic.

\textbf{Terminology.} A finite \emph{record} is a finite Galois quotient kept together with Frobenius. A \emph{native line} is a unitary Hecke character of the field in use, with no descent requirement. The joint compact group in (1.2) is as defined above, and towers are as in (1.3) below.

Throughout, $F$ is the base field, $R/F$ is a totally real or CM Galois extension and $K/F$ is a metabelian Galois extension of any signature. Take
\begin{equation}\label{eq:1.3}\tag{1.3}
F\subseteq X_0\subseteq R,\qquad Y/X_0\ \text{a tower},
       \qquad Y\subseteq M\subseteq P=YRK.
\end{equation}
Both $M$ and $Y$ may be nonnormal over $F$. Statements about classes refer to the relative group $\operatorname{Gal}(P/M)$.

\needspace{4\baselineskip}
\subsection*{Main results}

\begin{figure}[t!]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.94\textwidth,
  height=5.6cm,
  xmin=-4.1, xmax=4.1,
  ymin=0.0, ymax=0.66,
  xlabel={Normalized surface trace $a_1$},
  ylabel={Density},
  tick align=outside,
  grid=major,
  grid style={black!10},
  title={Marginal trace density of $a_1$: generic $\mathrm{USp}(4)$ vs.\ split $\mathrm{SU}(2)\times\mathrm{SU}(2)$ ($E[a_1^8]=84$ vs.\ $588$)},
  title style={font=\small, yshift=-2pt},
  label style={font=\footnotesize},
  tick label style={font=\scriptsize},
  legend style={at={(0.50,0.97)}, anchor=north, font=\scriptsize, fill=white, fill opacity=0.95, draw=black!35, legend columns=2, /tikz/every even column/.style={column sep=8pt}}
]
  \addplot[color=blue!75!black, line width=1.25pt] coordinates {(-4.0,0.0) (-3.95,0.0) (-3.9,0.0) (-3.85,0.0) (-3.8,1e-05) (-3.75,2e-05) (-3.7,4e-05) (-3.65,7e-05) (-3.6,0.00012) (-3.55,0.00019) (-3.5,0.00029) (-3.45,0.00042) (-3.4,0.0006) (-3.35,0.00081) (-3.3,0.00109) (-3.25,0.00142) (-3.2,0.00183) (-3.15,0.00231) (-3.1,0.00288) (-3.05,0.00355) (-3.0,0.00433) (-2.95,0.00522) (-2.9,0.00624) (-2.85,0.0074) (-2.8,0.0087) (-2.75,0.01016) (-2.7,0.01178) (-2.65,0.01359) (-2.6,0.01558) (-2.55,0.01778) (-2.5,0.02018) (-2.45,0.02281) (-2.4,0.02566) (-2.35,0.02876) (-2.3,0.03211) (-2.25,0.03572) (-2.2,0.0396) (-2.15,0.04376) (-2.1,0.0482) (-2.05,0.05295) (-2.0,0.05799) (-1.95,0.06335) (-1.9,0.06903) (-1.85,0.07503) (-1.8,0.08136) (-1.75,0.08802) (-1.7,0.09502) (-1.65,0.10236) (-1.6,0.11004) (-1.55,0.11806) (-1.5,0.12642) (-1.45,0.13513) (-1.4,0.14417) (-1.35,0.15354) (-1.3,0.16323) (-1.25,0.17325) (-1.2,0.18357) (-1.15,0.19418) (-1.1,0.20508) (-1.05,0.21624) (-1.0,0.22765) (-0.95,0.23928) (-0.9,0.25111) (-0.85,0.2631) (-0.8,0.27524) (-0.75,0.28747) (-0.7,0.29976) (-0.65,0.31207) (-0.6,0.32433) (-0.55,0.3365) (-0.5,0.34849) (-0.45,0.36024) (-0.4,0.37165) (-0.35,0.38262) (-0.3,0.39304) (-0.25,0.40276) (-0.2,0.4116) (-0.15,0.41935) (-0.1,0.42572) (-0.05,0.4303) (0.0,0.4323) (0.05,0.4303) (0.1,0.42572) (0.15,0.41935) (0.2,0.4116) (0.25,0.40276) (0.3,0.39304) (0.35,0.38262) (0.4,0.37165) (0.45,0.36024) (0.5,0.34849) (0.55,0.3365) (0.6,0.32433) (0.65,0.31207) (0.7,0.29976) (0.75,0.28747) (0.8,0.27524) (0.85,0.2631) (0.9,0.25111) (0.95,0.23928) (1.0,0.22765) (1.05,0.21624) (1.1,0.20508) (1.15,0.19418) (1.2,0.18357) (1.25,0.17325) (1.3,0.16323) (1.35,0.15354) (1.4,0.14417) (1.45,0.13513) (1.5,0.12642) (1.55,0.11806) (1.6,0.11004) (1.65,0.10236) (1.7,0.09502) (1.75,0.08802) (1.8,0.08136) (1.85,0.07503) (1.9,0.06903) (1.95,0.06335) (2.0,0.05799) (2.05,0.05295) (2.1,0.0482) (2.15,0.04376) (2.2,0.0396) (2.25,0.03572) (2.3,0.03211) (2.35,0.02876) (2.4,0.02566) (2.45,0.02281) (2.5,0.02018) (2.55,0.01778) (2.6,0.01558) (2.65,0.01359) (2.7,0.01178) (2.75,0.01016) (2.8,0.0087) (2.85,0.0074) (2.9,0.00624) (2.95,0.00522) (3.0,0.00433) (3.05,0.00355) (3.1,0.00288) (3.15,0.00231) (3.2,0.00183) (3.25,0.00142) (3.3,0.00109) (3.35,0.00081) (3.4,0.0006) (3.45,0.00042) (3.5,0.00029) (3.55,0.00019) (3.6,0.00012) (3.65,7e-05) (3.7,4e-05) (3.75,2e-05) (3.8,1e-05) (3.85,0.0) (3.9,0.0) (3.95,0.0) (4.0,0.0)};
  \addlegendentry{Generic $\mathrm{USp}(4)$ ($E[a_1^2]=1,\; E[a_1^4]=3$)}
  \addplot[color=green!55!black, dashed, line width=1.2pt] coordinates {(-4.0,0.0) (-3.95,0.0001) (-3.9,0.00039) (-3.85,0.00088) (-3.8,0.00155) (-3.75,0.00241) (-3.7,0.00345) (-3.65,0.00466) (-3.6,0.00605) (-3.55,0.0076) (-3.5,0.00932) (-3.45,0.0112) (-3.4,0.01324) (-3.35,0.01543) (-3.3,0.01777) (-3.25,0.02026) (-3.2,0.02288) (-3.15,0.02565) (-3.1,0.02855) (-3.05,0.03157) (-3.0,0.03473) (-2.95,0.038) (-2.9,0.04139) (-2.85,0.0449) (-2.8,0.04851) (-2.75,0.05223) (-2.7,0.05605) (-2.65,0.05997) (-2.6,0.06397) (-2.55,0.06807) (-2.5,0.07225) (-2.45,0.07651) (-2.4,0.08084) (-2.35,0.08525) (-2.3,0.08972) (-2.25,0.09425) (-2.2,0.09884) (-2.15,0.10349) (-2.1,0.10818) (-2.05,0.11291) (-2.0,0.11768) (-1.95,0.12249) (-1.9,0.12732) (-1.85,0.13218) (-1.8,0.13706) (-1.75,0.14195) (-1.7,0.14685) (-1.65,0.15175) (-1.6,0.15665) (-1.55,0.16155) (-1.5,0.16643) (-1.45,0.17129) (-1.4,0.17613) (-1.35,0.18094) (-1.3,0.18571) (-1.25,0.19044) (-1.2,0.19512) (-1.15,0.19974) (-1.1,0.20431) (-1.05,0.2088) (-1.0,0.21322) (-0.95,0.21756) (-0.9,0.22181) (-0.85,0.22595) (-0.8,0.22999) (-0.75,0.23392) (-0.7,0.23771) (-0.65,0.24138) (-0.6,0.2449) (-0.55,0.24826) (-0.5,0.25145) (-0.45,0.25447) (-0.4,0.25728) (-0.35,0.25989) (-0.3,0.26227) (-0.25,0.2644) (-0.2,0.26626) (-0.15,0.26781) (-0.1,0.26903) (-0.05,0.26986) (0.0,0.27019) (0.05,0.26986) (0.1,0.26903) (0.15,0.26781) (0.2,0.26626) (0.25,0.2644) (0.3,0.26227) (0.35,0.25989) (0.4,0.25728) (0.45,0.25447) (0.5,0.25145) (0.55,0.24826) (0.6,0.2449) (0.65,0.24138) (0.7,0.23771) (0.75,0.23392) (0.8,0.22999) (0.85,0.22595) (0.9,0.22181) (0.95,0.21756) (1.0,0.21322) (1.05,0.2088) (1.1,0.20431) (1.15,0.19974) (1.2,0.19512) (1.25,0.19044) (1.3,0.18571) (1.35,0.18094) (1.4,0.17613) (1.45,0.17129) (1.5,0.16643) (1.55,0.16155) (1.6,0.15665) (1.65,0.15175) (1.7,0.14685) (1.75,0.14195) (1.8,0.13706) (1.85,0.13218) (1.9,0.12732) (1.95,0.12249) (2.0,0.11768) (2.05,0.11291) (2.1,0.10818) (2.15,0.10349) (2.2,0.09884) (2.25,0.09425) (2.3,0.08972) (2.35,0.08525) (2.4,0.08084) (2.45,0.07651) (2.5,0.07225) (2.55,0.06807) (2.6,0.06397) (2.65,0.05997) (2.7,0.05605) (2.75,0.05223) (2.8,0.04851) (2.85,0.0449) (2.9,0.04139) (2.95,0.038) (3.0,0.03473) (3.05,0.03157) (3.1,0.02855) (3.15,0.02565) (3.2,0.02288) (3.25,0.02026) (3.3,0.01777) (3.35,0.01543) (3.4,0.01324) (3.45,0.0112) (3.5,0.00932) (3.55,0.0076) (3.6,0.00605) (3.65,0.00466) (3.7,0.00345) (3.75,0.00241) (3.8,0.00155) (3.85,0.00088) (3.9,0.00039) (3.95,0.0001) (4.0,0.0)};
  \addlegendentry{Split $\mathrm{SU}(2)\times\mathrm{SU}(2)$ ($E[a_1^2]=2,\; E[a_1^8]=588$)}
  \node[anchor=west, font=\scriptsize, draw=black!45, fill=white, rounded corners=1.5pt, inner sep=3.5pt, align=left] at (axis cs:-3.95, 0.42)
    {Theorem F, conditional lower density:\\ $\underline{\delta}(\pm a_1 > 0) \ge \frac{6-\sqrt{6}}{80} \approx 0.0444$};
\end{axis}
\end{tikzpicture}
\caption{Haar reference densities. The marginal density of the normalized trace $a_1$ under Haar measure on the generic group $\mathrm{USp}(4)$ is compared with that of independent split semicircles $a_1=x+y$ on $\mathrm{SU}(2)\times\mathrm{SU}(2)$; the eighth moments are $84$ and $588$, the latter being the split value in Theorem~G. Full equidistribution for the generic group remains open. Theorem~F proves the Haar means and covariances of $(a_1,a_2-1)$ and the conditional lower density $(6-\sqrt{6})/80$ of each trace sign shown in the box.}
\label{fig:haar-reference}
\end{figure}

\setcounter{maintheorem}{5}
\begin{maintheorem}[moments for every surface]\label{thm:F}
Let $F$ be totally real and take the fields of (1.3). For every abelian surface over $F$ use the normalized polynomial
\[
1-a_1u+a_2u^2-a_1u^3+u^4 .
\]
On each joint component the means of $a_1,a_1^2,a_2$ are the corresponding Haar means. If the geometric endomorphism algebra is $\mathbb Q$, the pair $(a_1,a_2-1)$ has mean zero and covariance matrix $I_2$ in each relative class. For a finite list of pairwise geometrically nonisogenous such surfaces the concatenated vector has identity covariance. Each sign of $a_1$ has conditional lower density at least $(6-\sqrt6)/80$. Over any fixed finite extension the simultaneous rational splitting fields of $r$ such generic surfaces have degree $8^r$ after composition with any fixed coefficient field, in conditional density one, as in \S10.4. These moment assertions leave full equidistribution for the generic group open.
\end{maintheorem}
For $H^1,H^2$ and $(H^1)^{\otimes2}$ in unitary normalization, the twists by representations of $\operatorname{Gal}(P/M)$ and a unitary Hecke character pulled from $Y$ have meromorphic continuation and the completed equation. Section 10 identifies the boundary divisors. In particular the primitive five of a generic surface and its four have no boundary divisors. The polarization contributes a pole for untwisted $H^2$. The all-primary condition in \S12.2 extends the completed results to larger solvable records. The weaker two-primary condition suffices for the nongeneric laws; \S12.3 specifies the missing arithmetic input for the general generic argument.

\begin{maintheorem}[mixed ordering]\label{thm:G}
Suppose $F$ is totally real and the field $D$ ordering the two independent planes of a surface with geometric algebra $\mathbb Q^2$ or a real quadratic field is quadratic of mixed signature. Include $D$ in the record of (1.3). In each compatible class the average of $a_1^i a_2^j$ for $i+2j\le8$ is obtained on split primes from $(a_1,a_2)=(x+y,2+xy)$ for independent semicircles, and on exchanging primes from $(0,-z)$ for a single semicircle. The split assertion holds for every marked moment $x^i y^j$ of total degree at most eight. In particular the eighth trace moments are 588 and zero, respectively. The return trace $z$ here has weight two. For a non-CM elliptic curve on $D$ the first eight moments on the ordered field hold whether or not it is geometrically isogenous to its conjugate. Section 11.7 gives the solvable extension of these prime results.
\end{maintheorem}
\begin{maintheorem}[arbitrary multiplicity]\label{thm:H}
Over a totally real or CM base, (1.2) holds in arbitrary dimension for the products of real multiplication and totally indefinite quaternionic building blocks of \S13 with at most two independent binary factors, under the ordering and finite multiplicity hypotheses there. One may include a CM part of arbitrary dimension splitting into lines over a totally real or CM Galois extension. The bound concerns the number of independent binary factors and is independent of the multiplicities.
\end{maintheorem}
\begin{maintheorem}[simultaneous potential modularity with avoidance]\label{thm:I}
Let $k$ be totally real. Fix finitely many abelian surfaces over $k$, each either generic or of type $B[C_2]$ with two independent planes exchanged by the component group, and a finite extension $P/k$. There is a single finite totally real Galois extension $H/k$, linearly disjoint from $P$, on which all these surfaces are modular in the sense of \cite[Theorem 9.2.8]{BCGP}. Over $H^J$ for every solvable $J\le\operatorname{Gal}(H/k)$ their first cohomologies have irreducible realizations by cuspidal fours with the prescribed parameters at every place. Appendix C proves this theorem. It supplies the common field for the cross-surface moments in Theorem F.
\end{maintheorem}

\needspace{4\baselineskip}
\subsection*{Relation to earlier work}
In the connected absolutely simple setting, Zywina \cite[Theorems 1.2 and 1.5]{Zy} gives the Weyl group after adjoining a fixed extension of the splitting field of the group, under the Mumford--Tate hypothesis. This already gives the one-surface generic dihedral calculation. Section 10.4 gives the joint generic degree $8^r$. The simultaneous assertions for $r\ge2$ require independence across surfaces.

Taylor \cite[\S\S4.1--4.2, proofs of Theorems 4.1--4.4]{NTa} already computes the generic five moments on a field of modularity and deduces positive proportions of primes of both trace signs over the original totally real field. For type $B[C_2]$ he also computes, on the ordered side after potential modularity, the moments $x^i y^j$ for $0\le i,j\le4$ and both marginal moments through eight. The extrema arguments use these auxiliary fields. Our moment formulas hold over the original field and in every compatible class on the towers and intermediates of (1.3). We obtain simultaneous identity covariance across generic surfaces and the conditional lower bounds $1/32$ and $(6-\sqrt6)/80$ for each trace sign. On the mixed ordering side we add the bidegrees $(5,1),(6,1),(5,2),(6,2),(7,1),(5,3)$ and their reversals, and determine the exchanging moments of Theorem G.

For Theorems F and G the potential modularity results of \cite[Theorems 9.2.8, 9.3.1 and 9.3.4]{BCGP} supply the initial surface input. We resolve the prescribed finite weights before choosing its field of modularity. Theorem I in Appendix C gives simultaneous modularity for correlations between distinct generic surfaces. The single-surface calculations are independent of that strengthening. In \S11 the standard and Rankin products already give both marginal eighth moments and every mixed moment through degree seven. Three mixed characters remain. We use constant terms on $E_7$ and $E_8$, twisted endoscopy for similitudes and an integer-order argument to determine them. The completed equations of \S10 and the first four return moments do not require those exceptional groups.

\textbf{Guide to the proofs.} Section~10 treats the first two cohomology groups and the generic case and proves Theorem~F, with Appendix~C for the simultaneous modularity of Theorem~I. Section~11 treats two planes over a quadratic field of mixed signature and proves Theorem~G. Section~12 extends these results to solvable groups beyond the metabelian case, and Section~13 proves Theorem~H. Section~14 collects open questions.

\setcounter{section}{9}
\section{The first two cohomology groups and the generic case}\label{sec:10}

\needspace{4\baselineskip}
\subsection{Resolving the finite record first}\label{subsec:10.1}
\needspace{3\baselineskip}
\noindent \textbf{(a) Potential modularity and conventions.}

Let $F$ be totally real. We call a surface \textbf{challenging} as in \cite[\S9.2]{BCGP} if it is generic (type A) or has two independent planes interchanged over a quadratic extension (type B with component group of order two). For these cases \cite[Theorem 9.2.8]{BCGP} supplies a totally real Galois extension, a completely split prime and an irreducible modular restriction. Theorem 9.3.1 there treats the untwisted continuation and equation for all surfaces. Theorem 9.3.4 there supplies a weight-zero cusp of trivial central character for a genus-one curve over a quadratic extension of a totally real field after a totally real Galois extension of the lower field. Neither potential modularity statement specifies disjointness from an arbitrary prescribed extension. We will not require this for the single-surface application.

Use the conventions of \S\S2.1--2.2 for normalized cohomology, local monodromy and the trace additive character. All symmetric and exterior powers are applied to the full parameter. A \emph{unit} means holomorphic and nonzero on $\Re s\ge1$ and $\Re s\le0$, including the boundaries, after the indicated removals. A completed equation means

\begin{equation}\label{eq:10.1}\tag{10.1}
\Lambda_k(s,W)=\left(\prod_v\varepsilon(s,W_v,\psi_{k,v})\right)
                         \Lambda_k(1-s,W^\vee).
\end{equation}
Products start in the right half-plane. For a unitary Hecke twist the dual has the inverse line. A tower means a finite tower of cyclic steps, including the empty tower. We treat the following family throughout \S\S10--11 unless specified.

\needspace{3\baselineskip}
\noindent \textbf{(b) Fields and twists.}

Let $F$ be totally real. Take any finite totally real or CM Galois $R/F$, a tower $T/F$, $T\subset E\subset TR$, and a tower $Y/E$. Take $K/F$ metabelian Galois of any signature. Set

\begin{equation}\label{eq:10.2}\tag{10.2}
P=YRK,\qquad Y\subset M\subset P .
\end{equation}
All inclusions allow equality. Extra quadratic ordering fields can be included in $K$. For completed assertions over $Y$ use every representation of $\operatorname{Gal}(P/Y)$ with \textbf{every native} unitary Hecke character of $Y$. Over $M$ use every representation of $\operatorname{Gal}(P/M)$ and a norm pullback from $Y$. The latter line can more generally start on any intervening base admitting the same reduction, including $M$ if $M$ is a tower over a subfield of $R$ containing $F$. This includes all intermediates of $YR/Y$ because they equal $YX'$ for $X'$ in $R$. At arbitrary $M$ the prime results use \textbf{every} relative class. When $D/F$ is quadratic one may start on $YD$, with its own native lines and record $P/YD$ after adjoining $D$ to $K$. These conventions do not confer arbitrary native twists on a nonnormal intermediate.

The finite reduction works also if the group of $K/F$ has an abelian normal subgroup with nilpotent quotient. This includes arbitrary finite composita of such records and of metabelian fields.

\textbf{Reduction lemma.} Suppose a parameter construction is defined over $F$ and commutes with restriction. To prove the completed assertions it suffices to prove the corresponding line assertions on every tower above every totally real field $k$ with $F\subset k\subset R$. The upper binary version uses towers over $kD$. The assertion applies to divisors computed by splitting off a known finite parameter before the reduction. The same reduction holds for good Euler products, or just for prime means of first traces.

Indeed pass from $M$ to $Y$ by induction, pulling the line out. Write $E=TX$ with $X=R^{\operatorname{Gal}(TR/E)}$ by restriction, so $Y/X$ is a tower. In $\Gamma=\operatorname{Gal}(P/Y)$ first resolve the \textbf{trivial} character of its image on $R$ by integral Brauer induction and multiply by the given character. A term is induction from the preimage $\Delta$ of an elementary subgroup $J$ of that image, with a representation there. Its field is $Z=Y R^J$. Its group embeds in $J\times\operatorname{Gal}(K/F)$. Since $J$ is nilpotent, $\Delta$ is abelian by nilpotent. For an upper test replace $Y$ by $YD$ in this argument.

Every irreducible of such a $\Delta$ is induced from a line on a subnormal subgroup. Take an eigenspace of the abelian normal subgroup. Its inertia group is subnormal as its image in the nilpotent quotient is subnormal. The inertia representation on the eigenspace has nilpotent image, being central by nilpotent. For completeness in a faithful irreducible of a nonabelian nilpotent group take a noncentral element central modulo the center. Together with the center it generates an abelian normal nonscalar subgroup, so Clifford induction reduces to smaller order. All subgroups in the nilpotent group are subnormal. Pull back and compose. Thus each term comes from a line on a tower over $Z$. The field $R^J$ contains $X$ and is totally real or CM, the latter quadratic over its totally real part containing $F$. The resulting fields are exactly of the permitted kind for this reduction. In the upper version first compose that real part with $D$.

At each place use local Mackey decomposition, induction invariance of $L$ and the tensor projection formula including the auxiliary special linear factor. The product of the local induction constants for the trace character is one by induction of the trivial line and the two zeta equations. This proves (10.1) under integral projection. For prime means use only degree-one lifts, higher relative degrees costing $O(\sqrt B)$ through norm $B$ in a fixed field. A relative indicator on $M$ induces to a positive multiple of the corresponding ambient indicator. For a marked split test first move to $YD$ and project there. For a symmetric split or inert test composed with the surface polynomial use the lower field, inserting the quadratic component indicator. This proves the reduction.

\needspace{3\baselineskip}
\noindent \textbf{(c) Choice of the potential extension.}

For a term above $k$ write $Z_1$ for the resulting tower field. Suppose $H/k$ is totally real Galois, giving the required cusps on $H^J$ for each solvable $J\le\operatorname{Gal}(H/k)$, or on $H^JD$ in the upper version. Resolve the trivial character of $\operatorname{Gal}(Z_1H/Z_1)$ by integral Brauer. The field of a term is $Z_1 H^J$, a tower over $H^J$, using the \textbf{actual restriction embedding}. In the upper version it is a tower over $H^JD$. Every line is pulled by norm and multiplied by the Brauer line. A parameter given by induction or tensor induction from $D$ is evaluated on this field or its ordered quadratic, using the split algebra when necessary. This proves the assertions once the corresponding tower tests are proved. No passage from a cusp over $H$ to its change over an arbitrary nonsolvable compositum occurs. No avoidance of the finite record was required.

\needspace{3\baselineskip}
\noindent \textbf{(d) Native characters at intermediate fields.}

For instance take a nonnormal cubic $M/Y$ with closure $P$ of group $S_3$, $R=F=Y$ totally real, and $K=P$. The subnormal proper subgroups lie in the alternating group. A line native to $M$ need not even have induced finite character lying in the span of subnormal line inductions after arbitrary finite enlargement. For an explicit obstruction take the regular module in \S6.1(b) immediately after (6.2) at a prime $l>3$, and induce the line on the regular module given by summing the coordinates in the subgroup generated by a fixed transposition. Extend trivially across that subgroup before inducing as in \S6.1. Its value distinguishes two lifts differing by a commutator with the stable closure of the transposition. In detail this closure maps onto $S_3$ and its derived group contains the augmentation submodule by repeated coprime commutation. The line is nontrivial there, so the real part of the induced character drops from one at a suitable modified lift. Both elements normally generate that closure in itself. Indeed they coincide modulo its derived subgroup, and any nontrivial quotient of this solvable group has a nontrivial abelian quotient. A subnormal subgroup containing either must therefore contain the closure, by intersection with it. This holds for each conjugate of the subgroup, and all its lines take the same value on the two elements. For any finite enlargement take invariants by the kernel of projection. An inflated character is recovered unchanged, while each subnormal line induction gives zero or a line induction from the projected subnormal subgroup. Indeed each kernel orbit of cosets contributes a line precisely when its stabilizer acts trivially on the inducing line, and these orbits are the cosets in the quotient. Thus an expression upstairs would already give one downstairs. The regular module is realized by choosing a cyclic extension branched at one place of a completely split fibre and split at the others by Grunwald--Wang, then taking all conjugates. This is a limitation of the stated induction proof, not a negative answer about the analytic functions themselves.

\needspace{4\baselineskip}
\subsection{The four and the primitive five}\label{subsec:10.2}
\begin{theorem}
Let $A/F$ be an abelian surface with scalar geometric rational endomorphisms, over a totally real field. Use (10.2) and all the twists there. Write $V$ for its unitary first cohomology and $W=\wedge^2 V-1$ for primitive second cohomology. The completed products of $V,W$ with these twists have single-valued whole-plane meromorphy of finite order, (10.1) and both closed exterior unit properties. So do products with $V^2-1,W^2-1,VW$ in the parameter ring, and all cross products between these two basic parameters of geometrically nonisogenous generic surfaces. Here multiplication is tensor product. For $V^2,W^2$ and $\wedge^2V$ themselves restore the finite parameter with the same line. In particular untwisted normalized second cohomology has a simple pole at one.
\end{theorem}
\needspace{3\baselineskip}
\noindent \textbf{(a) Two actual cusps.}

Work on any tower over the solvable fixed field in \S10.1(c) for one generic surface, using \cite[9.2.8]{BCGP} and the proof of 9.3.1, or Appendix C for several. The normalized four is cuspidal by absolute irreducibility on opens and the first-splitting criterion. Its connected derived image is $\mathrm{Sp}_4$ by \cite[Theorem 2.16 and the type A calculation]{FKRS}. The real and complex parameters and all finite parameters are tempered after normalization. It admits no nontrivial unitary self twist: a self twist has fourth power one by central characters, so compare Galois traces on the finite kernel and use Schur's lemma. It is self-dual of trivial determinant.

The exterior square gives a unitary isobaric six by \cite[Theorem 5.3.1]{Ki} and \cite{Hen}, strongly at every place. For partial products outside a common finite set use \cite[Theorem 1.1]{Sha} for the twisted exterior and symmetric squares. For a nontrivial unitary line at one neither can have a pole since their product is a regular nonzero Rankin square and neither vanishes. For the trivial twist the exterior product has a pole by the symplectic transfer on the initial totally real field (\cite[8.3.2]{BCGP}, 9.3.1). Equivalently the Kim transfer there contains the trivial line. That line persists by prime cyclic change of the entire six and isobaric uniqueness. It occurs just once on the current tower since the Rankin square has a simple pole and the symmetric square cannot vanish. Thus the symmetric square is a unit at one for \textbf{every} line, and the only rank-one constituent of the six is the displayed line. Partial products suffice for these counts. In particular the remaining five is a self-dual unitary isobaric sum.

If it splits it must be a two and a three. On determinant-one symplectic parameters one has

\begin{equation}\label{eq:10.3}\tag{10.3}
\wedge^2 W=\operatorname{Sym}^2 V .
\end{equation}
Indeed the action on the primitive five is orthogonal with finite kernel in the symplectic group and its differential identifies the two ten-dimensional Lie algebras. This is also checked on the two diagonal coordinates. The exterior square of the two contributes its determinant, a Hecke line. Twist by its inverse. The remaining exterior square of the three is a standard dual times determinant and the cross term is a Rankin product of distinct ranks. Both are units at one. Hence the left side has a pole, contradicting the right side. The five is cuspidal. In particular its parameters are the primitive ones at \textbf{all} places by cancellation in the six.

The primitive representation of the connected group remains irreducible under finite restriction by the same Lie isogeny to the orthogonal five. Thus no nontrivial self twist occurs for it either. Neither argument uses an attachment theorem for a nonregular cusp on a mixed field.

\needspace{3\baselineskip}
\noindent \textbf{(b) Comparisons and projection.}

For geometrically nonisogenous generic surfaces the connected derived image is the product. A proper subdirect Lie algebra would be a graph on the simple algebra of type $C_2$. Its automorphisms are inner, and the diagonal in the adjoint product is its own normalizer. The two fours would be projectively identified on an open subgroup. Their multipliers are equal, so after at most a quadratic further change the actions agree. This contradicts Faltings, since the surfaces are geometrically simple. The same argument for a list uses the simple projections. A twist identification of equal ranks between different surfaces, even with an imaginary norm shift, would identify their endomorphism traces at good places. Indeed replacing a representation $U$ by any scalar twist leaves $U\otimes U^\vee$ unchanged. One connected simple factor acts trivially on one endomorphism space and nontrivially on the other. Equality of these traces cuts out a proper closed subset, so Chebotarev excludes it on all good Frobenius elements together. Different ranks have no Rankin pole.

In a self product with a unitary line remove the Hecke factor of that line. At any point of real part one absorb the imaginary translation in the line. The simple Rankin pole occurs exactly for trivial resulting line by absence of self twists, and cancels the simple Hecke pole. Everywhere else on that boundary both factors are units. For the other products use standard and Rankin nonvanishing and the pole criterion. Good purity or absolute convergence handles the open right exterior and the dual equation handles the left. Apply both integral inductions of \S10.1. Finite meromorphic order follows from ordinary completed standard and Rankin estimates and closure under integral quotients as in \S2.2. No entireness inside the strip is asserted.

In general for a finite representation $\tau$ and unitary line $\chi$, the pole order of the restored finite product at $1+it$ is

\begin{equation}\label{eq:10.4}\tag{10.4}
\dim\operatorname{Hom}(1,\tau\otimes\chi|\cdot|^{it}),
\end{equation}
using Weil parameters. By integral Brauer induction each character term has the Hecke pole exactly for a trivial twist, and reciprocity gives the formula. There are no other right exterior divisors and the left follows by reflection. In particular a non-finite line after translation cannot contribute.

\needspace{3\baselineskip}
\noindent \textbf{(c) Prime consequences.}

For one generic surface these are the moments in Taylor \cite[\S4.1, proof of Theorems 4.1--4.2]{NTa} over a field of modularity. In his two trace coordinates $s,t$, the five identities give $\mathbb E(s+t)=0$, $\mathbb E(st)=-1$, $\mathbb E(s^2+t^2)=3$, $\mathbb E(st(s+t))=0$ and $\mathbb E(s^2t^2)=2$. Thus $s+t$ and $1+st$ are centered, have second moment one and have mixed moment zero. The two inductions in \S10.1 give these conclusions over the original field and in every indicated class. The common field of Theorem I adds the cross terms for distinct surfaces.

Write the normalized good polynomial as $1-a_1 u+a_2u^2-a_1u^3+u^4$. In \textbf{every} relative class over every $M$ in (10.2) the real variables

\begin{equation}\label{eq:10.5}\tag{10.5}
a_1,\quad a_2-1
\end{equation}
have means zero and covariance matrix the identity. Concatenate the pairs for any finite list of pairwise geometrically nonisogenous generic surfaces and the answer is still the identity. Indeed these are traces of $V,W$. Apply the logarithmic derivative and Wiener--Ikehara argument of \S2.7(d) to the five removed or nonconstant modes in the theorem and to each cross mode. Good higher prime powers converge absolutely to the right of one half. Each bounded real and imaginary coefficient sequence becomes nonnegative on adding a fixed multiple of the ordinary prime sequence. Subtract its main term and use partial summation. Character expansion and Chebotarev give the indicated conditional means, with natural prime cutoff. In particular the first two trace moments are zero and one, and the first two middle-coefficient moments one and two. This proves all polynomial tests of ordinary degree at most two in the two coefficients. It does not prove the generic Haar law.

There are quantitative sign statements without assuming the existence of sign densities. For any centered real $f$ from (10.5), or a real linear combination of these coordinates, let $\sigma^2$ be the squared coefficient norm and $-a\le f\le b$ with $a,b>0$. Since $f^2\le b f_++a f_-$ and the positive and negative parts have asymptotically equal averages, each has lower mean at least $\sigma^2/(a+b)$. Thus the conditional lower densities for $f>t$ and $f<-t$ are at least

\begin{equation}\label{eq:10.6}\tag{10.6}
\frac{(\sigma^2/(a+b)-t)_+}{b-t},
        \qquad \frac{(\sigma^2/(a+b)-t)_+}{a-t}
                    \quad(0\le t<\min(a,b)).
\end{equation}
In particular each sign of $a_1$ has lower density at least $1/32$. For $a_2-1$ one can take $(a,b)=(3,5)$ from $a_2=2+xy$ in symplectic torus coordinates, giving $1/40$ and $1/24$. Moreover zero trace has density zero by connected monodromy and algebraic Chebotarev, also after each fixed finite change. More generally every fixed level of a nonconstant linear combination in (10.5) has density zero: over the finite base clear the square root of the multiplier by squaring the odd part separately. The resulting polynomial is nonidentically zero by the independent symplectic tori (for only even coordinates use the unsquared equation). For a nonalgebraic level there are no primes if the coefficients are algebraic. For arbitrary real coefficients take a basis over the real algebraic numbers of their span together with the level, and apply the algebraic argument to one nonconstant resulting relation.

\needspace{4\baselineskip}
\subsection{The cohomology of an arbitrary surface}\label{subsec:10.3}
\begin{theorem}
Let $A/F$ be any abelian surface over a totally real field. Use the fields, twists and conventions of \S10.1. For unitary first and second cohomology, and also for the tensor square of first cohomology, all the indicated completed products are meromorphic on the plane and satisfy (10.1). For first cohomology with finite twists alone the products are units on both closed exteriors. For all three products with arbitrary permitted twists separate the torus and finite parameters described below. The remainder is a unit on both closed exteriors. The separated part has exactly the Hecke divisors counted below. In particular for finite twists and no native line the order at one is the dimension of invariants of the weight-zero algebraic representation tensored with the twist. In the second cohomology case these are precisely the corresponding divisor classes by the divisor theorem for abelian varieties (or Faltings and a polarization). The polarization alone prevents a blanket unit claim.
\end{theorem}
On every compatible component in (10.2) the prime averages of $a_1,a_1^2,a_2$ are their conditional Haar averages in the actual joint compact group. For $a_1$ this is zero. For $a_1^2,a_2$ the averages are the traces of the component on the connected invariants of the tensor and exterior square, respectively. When only the relative class is specified average over its compatible components in the joint finite image. Only in the generic case does the single formula $(0,1,1)$ apply without any attention to the component or endomorphism type. For instance a square of a non-CM elliptic curve has $a_1=2x$ and $a_2=2+x^2$, giving $(0,4,3)$.

\needspace{3\baselineskip}
\noindent \textbf{(a) Case calculation.}

Use the algebra alternatives proved in \S4.5(a). The generic case is \S10.2. For all others the following is a direct proof. The common input for a regular weight-two binary on a totally real base with full connected special linear image can be taken on totally real fields: apply \cite[5.4.1]{BLGGT} to the polarized systems (determinant alternating, totally odd), use descent as in \S2.3 at solvable fixed fields, and identify local parameters by semisimplified compatibility and tempered purity. Alternatively take the CM auxiliary of \S3.1 there, descending a regular plane over totally real or CM fixed fields as in that proof, and use \S2.6 at finite places. At real infinity the plane is determined by its weights. The finite determinant correction in \S4.2 is even at the real places. On the orthogonal multiplicity space identify a real conjugation by its projective representative $M$ with $M^2=\pm1$. If $M^2=-1$ one must check oddness separately. We verify this in part (b). One can always use the CM route, which imposes no real oddness premise at the input.

\begin{itemize}[leftmargin=*,itemsep=2pt]
\item With two independent non-CM planes $U,U'$ already ordered, use their joint potential binary realization on the solvable fixed fields, then cyclic change. For a quadratic exchange over a totally real or CM ordering field use the simultaneous auxiliary of \S3.1 over a CM Galois field containing that ordering field. Solve the ordered planes over the solvable fixed fields composed with the ordering field by \S2.6 there and the regular descent of \S3.1. The auxiliary itself is Galois over the totally real starting field by the imaginary quadratic trick of \S3.1. This variant of \S10.1(c) uses only that the auxiliary is Galois and has the stated solvable fixed-field realizations. For a mixed quadratic use \S11.1. The ordered tensor products have no translated dual pole by projective independence. The symmetric squares are cuspidal. For normalized determinant one the ordered exterior square is $2+UU'$ and the ordered tensor square has the finite term $2$, the two symmetric squares and two copies of $UU'$. On a quadratic field term of the induction let $\epsilon$ be its quadratic character. Then
\end{itemize}
\begin{equation}\label{eq:10.7}\tag{10.7}
\wedge^2\operatorname{Ind} U
       =1+\epsilon+\operatorname{As}^- U,\qquad
 (\operatorname{Ind}U)^{\otimes2}
       =1+\epsilon+\operatorname{Ind}\operatorname{Sym}^2 U+
                    \operatorname{Ind}(UU^c).
\end{equation}
The exterior cross pair changes sign when the two slots are exchanged. The last term of the tensor square uses both ordered cross positions. Formula (10.7) holds on every local group by the ordinary induction identities with monodromy, with the split version where appropriate. Use \S11.3 for exact Asai equations and units in the independent case. The component means for the two second-order tests are both two on split components and zero on exchanging ones.

\begin{itemize}[leftmargin=*,itemsep=2pt]
\item With a repeated non-CM class or indefinite quaternion algebra use the genuine decomposition $V=r\otimes T_0$ of \S4.2, with $T_0$ finite and $r$ a normalized weight-two plane of determinant $\delta$ of finite order. For the tensor square separate $\delta T_0^{\otimes2}$ and retain $(\operatorname{Sym}^2r)T_0^{\otimes2}$. For the exterior square separate $\delta\operatorname{Sym}^2T_0$ and retain $(\operatorname{Sym}^2r)\det T_0$. The multiplicity field is metabelian by the orthogonal plane calculation, so it can be adjoined to $K$. For first cohomology use $r$ with the same finite bookkeeping. At every finite place the factors come from the genuine tensor action on cohomology, with $r$ recovered as $\operatorname{Hom}$ for the full matrix algebra after the finite scalar correction. The weights at infinity are one of each and the multiplicity space has type $(0,0)$.
\item For one CM and one non-CM class the two curves are defined up to isogeny over $F$. The CM plane becomes two algebraic lines over the multiplication quadratic. Use it by induction there for each cross term with the other binary and apply \S10.1 on that ordered side. The non-CM tensor square separates its determinant. All purely CM terms and the other determinant use part (c).
\item For potentially abelian $A$ use part (c) throughout.
\end{itemize}
\needspace{3\baselineskip}
\noindent \textbf{(b) Real places of the multiplicity plane.}

Use the actual action of complex conjugation on rational Betti homology in a real splitting of the multiplicity algebra. The Riemann form is the product of the positive symmetric multiplicity form of \S4.2 and an alternating form on the second real plane, by the matrix commutant. Conjugation reverses this Riemann form, since it acts by minus one on the Tate line. Its action is $M\otimes P$, where the real multiplicity matrix $M$ preserves the positive form after the normalization of \S4.2. Hence $\det P=-1$ and $P^2=M^{-2}$ by the order of conjugation. Already the negative determinant gives two real eigenvalues, excluding $P^2=-1$. Thus $M^2=1$ and the scalar correcting cochain has square one there. In particular $r$ is odd in arithmetic determinant convention. At the Hodge structure the endomorphism matrices preserve the complex structure, leaving the weight-one two-plane with its usual real Weil action. Tensoring a weight-two real plane by sign does not change it. This proves the needed infinity identification. Over a complex completion the paired weights themselves suffice.

\needspace{3\baselineskip}
\noindent \textbf{(c) The abelian part and prime passage.}

For a potentially abelian summand with arbitrary finite twist take the joint finite group cutting out the connected torus as in \S4.4. On a weight stabilizer the algebraic weight extends to the preimage of a cyclic subgroup of the component group by choosing a scalar root. For an \textbf{integral} decomposition over the whole stabilizer one can instead lift its finite projective multiplicity action by Tate vanishing \cite[Theorem 2.1.1]{Pat} on the absolute Galois group of the stabilizer field. More explicitly choose the weight space, on which the connected subgroup acts by scalars. Its map into the projective group has finite image. Choose determinant-one representatives, with finite scalar cocycle. A continuous correcting cochain with values in roots of unity exists by Tate's theorem and has finite image. Removing the resulting linear finite representation leaves a genuine scalar character. It is geometric on a finite extension and hence geometric on the stabilizer field, and is an algebraic Hecke character by the one-dimensional theorem of Serre \cite[Ch. III]{SeA}. Induce back over the orbit.

After normalizing, this gives terms induced from unitary algebraic-origin Hecke lines times finite representations. These are identities of local parameters as well. At finite places take a coefficient prime away from the residue characteristic: the character on the connected subgroup is a monomial in CM lines, and the finite part is the actual quotient action. Compatibility across coefficient embeddings follows also by forming the Hecke and finite inductions at one coefficient prime, then comparing good polynomials with the geometric system at every other coefficient prime by Chebotarev. At infinity the induced Hodge types agree by labelled weights. In the event of equal Hodge indices one must keep the real sign. One can check the entire real parameter from the Hodge multiplicities and the trace of arithmetic complex conjugation alone in each pure weight here. Nonbalanced pairs induce a two-dimensional real Weil parameter determined by the complex weights, and contribute zero to this trace. The remaining balanced space has a single Hodge index pair and its two sign multiplicities are determined by its dimension and the corrected trace. The direct sum of the induced Galois terms has exactly this total arithmetic trace by construction. This argument precedes any analytic twist. For the pure CM factors this can be seen directly using their Betti lines: the Hodge decomposition is the eigenspace decomposition for the CM action after a field of definition, with both the characters of the connected torus and their multiplicities so obtained. At a real place the conjugation interchanges the $(1,0)$ and $(0,1)$ spaces in first cohomology. In the two tensor slots it therefore exchanges $(1,0)\otimes(0,1)$ with the reversed space. In the exterior square the mixed subspace is the tensor of the two opposite spaces with the negative exchange, giving trace $-g$ in dimension $g^2$ for a CM block of dimension $g$. These signs are also read in the arithmetic representation by Betti comparison at real conjugation: on each conjugate pair of induced weights the exchange trace is zero, and on a fixed balanced weight the sign is the value of conjugation after the Tate correction. The latter comparison uses the finite or one-dimensional character on the stabilizer, with the de Rham and Betti conventions of the algebraic Hecke correspondence. In particular for a balanced Hodge line of type $(j,j)$ its arithmetic conjugation eigenvalue is $(-1)^j$ times its unitary sign. This matches the normalized real Weil parameter. For the full mixed subspace in the exterior square the preceding trace $-g$ is the \textbf{Betti conjugation} trace, before this Tate correction.

For each induced term count (10.4) on its source field with the Hecke product there. This includes resonances with the native character. In first cohomology every CM line at every embedding has unequal indices. On a totally real starting field it cannot be cancelled by a line from that field, but on a field ordering the CM action an arbitrary native character \textbf{can} cancel it. For a finite twist alone no such cancellation occurs. In normalized weight zero without a native line, the contributing spaces are precisely connected invariants by Zariski density. The finite spaces may equivalently be computed after trivializing all components and restoring their action. Character projection, the prime argument in \S10.2(c) and ordinary Chebotarev now give the stated moments. For refinement by the actual component field, the ordered, exchanged and multiplicity cases require only the quadratic and metabelian data already included above. In the one-CM case the quadratic ordering field suffices. In the purely toric case the finite record was arbitrary throughout. The compact-group average of a representation over a component is its trace on connected invariants, since averaging the connected unitary action projects onto those invariants.

\needspace{4\baselineskip}
\subsection{Independent dihedral splitting fields and trace signs}\label{subsec:10.4}
Let $A_1,\ldots,A_r$ be pairwise geometrically nonisogenous surfaces of \S10.2. Fix any number field $B$ of coefficients. Over \textbf{any fixed finite extension} of the original base and in \textbf{each} class of any fixed finite Galois record there, conditionally with natural density one the good arithmetic Frobenius quartics are ordinary, remain irreducible after every positive powering of their roots, and their joint splitting field after composition with $B$ has group

\begin{equation}\label{eq:10.8}\tag{10.8}
D_4^r
\end{equation}
over $B$, with $D_4$ of order eight. In particular the reductions are geometrically simple. We give the argument to make the simultaneous fixed-coefficient and class quantifiers explicit. For $r=1$ the group over each fixed coefficient extension already follows from \cite[Theorem 1.5]{Zy} in this connected generic case. We require independent generators in all $r$ coordinates. The arithmetic argument is separate from an angular limit theorem.

\needspace{3\baselineskip}
\noindent \textbf{(a) Residual independence.}

For all sufficiently large rational primes $l$, the commutator image on each four-dimensional residual module is $\mathrm{Sp}_4(\mathbb F_l)$ by the full residual image for type A recalled in \cite[proof of Lemma 9.2.2, p. 461]{BCGP}, \cite{SeV}. The commutator image on the list is the product for all sufficiently large $l$. Indeed the symplectic groups are perfect with simple projective quotients. A subdirect obstruction would force a graph on two projective quotients, by Goursat and induction on the number of factors (a surjection from a product to a nonabelian simple group uses just one factor). The projective isomorphism is induced by a linear similitude by \cite[Theorem 5.6.4]{OM}, since the field is prime and the characteristic odd. The centralizer in projective similitudes is trivial: a projective centralizer gives a scalar discrepancy character of the perfect group and an ordinary centralizer is scalar. Normalization of the graph by the original Galois image thus identifies the two projective representations on the entire group. Infinitely many such primes for a fixed pair would give equality of their endomorphism traces at every common good place by reduction, contradicting the independent simple Lie factors in \S10.2. Joint independence over any finite collection of sufficiently large distinct $l$ follows again by Goursat, since the orders of the projective symplectic simple groups strictly increase.

\needspace{3\baselineskip}
\noindent \textbf{(b) Three local counts.}

Take $l$ split in the normal closure of $B$. In a multiplier coset $d\in\mathbb F_l^\times$ of the symplectic similitudes each of the following separable polynomial types has proportion bounded below by an absolute positive constant, uniformly for large $l$.

\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item Four linear factors. Choose two distinct pairs $a,d/a$ in the prime field avoiding repetitions. There are $\gg l^2$ distinct polynomials and diagonal representatives whose centralizers in the symplectic group have order $(l-1)^2$.
\item Two linear factors and an irreducible quadratic. Use one such pair and one conjugate pair outside the prime field of norm $d$ from the quadratic field. Realize them on orthogonal symplectic planes by the two matrices of determinant $d$. There are $\gg l^2$ choices up to permutations and the centralizer has order $(l-1)(l+1)$.
\item An irreducible quartic. Use multiplication by $a$ in the quartic extension with $a^{l^2+1}=d$. Among $l^2+1$ choices at most two lie in its quadratic subfield. Frobenius orbits of the others have size four. Use the symplectic form
\end{enumerate}
\[
(u,v)\longmapsto\operatorname{Tr}(buv^{l^2}),
                \qquad b^{l^2}=-b,\quad b\ne0 .
\]
It is alternating by conjugation and nondegenerate by trace duality. The symplectic centralizer consists of the norm-one multipliers and has order $l^2+1$.

In each case one class under symplectic conjugation per polynomial suffices, since the whole multiplier coset has the order of the symplectic group. The class sizes follow by commuting with the simple spectrum and then imposing the pairing. All three lower bounds follow.

\needspace{3\baselineskip}
\noindent \textbf{(c) Global deduction.}

For each coordinate separately require type 2 and then type 3 there, with type 1 on all other coordinates. For each of these $2r$ tests the probability is bounded below by a positive constant depending on $r$, conditional on a coset of the full product of commutators. Across $m$ selected primes it is an independent finite counting problem within each such coset. By finite Chebotarev the upper natural density missing any specified pattern at all these primes is at most $(1-c_r)^m$. Let $m$ increase. Factorization of each separable reduction gives an element of the Galois group over $B$ since the reducing prime splits there. More explicitly choose a prime of the joint splitting field above that rational prime. Every polynomial has separable reduction, so these extensions are unramified and Frobenius has the required cycle types simultaneously. The symplectic reciprocal pairing bounds the group by the product of the dihedral groups. In each individual coordinate a transposition and a four-cycle generate the full dihedral group, regardless of their choices, and both have been obtained with trivial other coordinates. This proves (10.8). One may discard collisions of every powered spectrum at once by bounded degree of roots of unity and algebraic Chebotarev on the connected symplectic group. Ordinarity follows at absolute degree-one primes by excluding each possible integral value of the normalized middle coefficient in $[-2,6]$, just as in \S5.1. Transitivity survives powering and excludes a proper isogeny factor over any finite residue extension. All conclusions pass to an arbitrary fixed base extension by degree-one projection as in \S5.1 and to any positive-density class by deletion of a null set.

\needspace{3\baselineskip}
\noindent \textbf{(d) Quantitative angular consequence in the fields of \S10.2.}

Taylor \cite[\S4.1, Theorem 4.1]{NTa} already obtains positive proportions on both sides of zero. We seek an explicit lower density in each relative class, improving the $1/32$ obtained in \S10.2(c).

In each class of that theorem set $t=a_1$, $b=a_2-1$ for a specified surface. Its torus coordinates give $2|t|\le3+b$ from the two nonnegative products $(2\pm x)(2\pm y)$. On passing to a subsequence where the average of $|t|$ tends to $m$, the moments of \S10.2 imply

\begin{equation}\label{eq:10.9}\tag{10.9}
2\le3m+\sqrt{1-m^2},
           \qquad m\ge(6-\sqrt6)/10 .
\end{equation}
Indeed multiply by $|t|$, use $\mathbb E b=0$ and Cauchy on the centered absolute trace, with both second moments one. Solving on $m<2/3$ gives the displayed bound and the rest is automatic. As $\mathbb E t=0$ and $|t|\le4$, each sign has conditional lower density at least $(6-\sqrt6)/80$, improving (10.6) in this case. These bounds survive the simultaneous requirements (10.8), ordinarity and geometric simplicity for the whole list, by deletion of a conditional null set. Taking $B$ successively to contain the previous splitting fields gives infinitely many mutually independent batches in either sign and the specified class. The density assertion is for each \textbf{fixed} $B$, with no uniform estimate in a growing field.

\section{Two planes over a quadratic field of mixed signature}\label{sec:11}

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[scale=0.68, >=stealth]
  \definecolor{knownBlue}{RGB}{212,226,244}
  \definecolor{knownStroke}{RGB}{32,78,140}
  \definecolor{openGray}{RGB}{188,188,188}
  \definecolor{openStroke}{RGB}{85,85,85}
  \definecolor{newGreen}{RGB}{224,245,230}
  \definecolor{newStroke}{RGB}{18,112,56}
  \definecolor{excepAmber}{RGB}{252,235,196}
  \definecolor{excepStroke}{RGB}{168,96,0}
  \definecolor{endoViolet}{RGB}{236,222,248}
  \definecolor{endoStroke}{RGB}{104,38,148}

  \begin{scope}[yshift=11.4cm]
    \node[anchor=west, font=\bfseries\small] at (-0.6, 9.95)
      {(a) Prior literature (\cite[\S4]{NTa}): ordered bidegrees $0\le i,j\le 4$ and marginals through degree $8$};
    \draw[->, line width=0.7pt] (-0.3, -0.3) -- (9.1, -0.3) node[right, font=\scriptsize] {$i$};
    \draw[->, line width=0.7pt] (-0.3, -0.3) -- (-0.3, 8.9) node[above, font=\scriptsize] {$j$};
    \foreach \k in {0,...,8}{
      \node[font=\tiny] at (\k, -0.68) {$\k$};
      \node[font=\tiny] at (-0.68, \k) {$\k$};
    }
    \foreach \i in {0,...,8}{
      \foreach \j in {0,...,8}{
        \pgfmathtruncatemacro{\s}{\i+\j}
        \ifnum\s<9
          \pgfmathtruncatemacro{\isknown}{0}
          \ifnum\i<5 \ifnum\j<5 \pgfmathtruncatemacro{\isknown}{1}\fi\fi
          \ifnum\i=0 \pgfmathtruncatemacro{\isknown}{1}\fi
          \ifnum\j=0 \pgfmathtruncatemacro{\isknown}{1}\fi
          \ifnum\isknown=1
            \fill[knownBlue, draw=knownStroke, line width=0.55pt] (\i-0.36, \j-0.36) rectangle (\i+0.36, \j+0.36);
            \node[font=\tiny, text=knownStroke!90!black] at (\i, \j) {$+$};
          \else
            \fill[openGray, draw=openStroke, dashed, line width=0.55pt] (\i-0.36, \j-0.36) rectangle (\i+0.36, \j+0.36);
            \node[font=\tiny\bfseries, text=black!85] at (\i, \j) {?};
          \fi
        \fi
      }
    }
    \node[anchor=north west, draw=black!35, fill=white, rounded corners=1.5pt, inner sep=4pt, font=\scriptsize, align=left] at (5.7, 8.4)
      {\textcolor{knownStroke}{\textbf{$+$}} Known on modular field \cite[\S4]{NTa}\\
       \textcolor{openStroke}{\textbf{?}} 12 open bidegrees ($i+j\le 8$):\\
       $(5,1),(6,1),(5,2),(6,2),(7,1),(5,3)$ \& rev.};
  \end{scope}

  \begin{scope}[yshift=0.0cm]
    \node[anchor=west, font=\bfseries\small] at (-0.6, 9.95)
      {(b) This paper (Theorem G): all $45$ split bidegrees $i+j\le 8$ over original tower classes + exchanging weight $8$};
    \draw[->, line width=0.7pt] (-0.3, -0.3) -- (9.1, -0.3) node[right, font=\scriptsize] {$i$};
    \draw[->, line width=0.7pt] (-0.3, -0.3) -- (-0.3, 8.9) node[above, font=\scriptsize] {$j$};
    \foreach \k in {0,...,8}{
      \node[font=\tiny] at (\k, -0.68) {$\k$};
      \node[font=\tiny] at (-0.68, \k) {$\k$};
    }
    \foreach \i in {0,...,8}{
      \foreach \j in {0,...,8}{
        \pgfmathtruncatemacro{\s}{\i+\j}
        \ifnum\s<9
          \pgfmathtruncatemacro{\cat}{1}
          \ifnum\i<5 \ifnum\j<5 \pgfmathtruncatemacro{\cat}{0}\fi\fi
          \ifnum\i=0 \pgfmathtruncatemacro{\cat}{0}\fi
          \ifnum\j=0 \pgfmathtruncatemacro{\cat}{0}\fi
          \ifnum\i=6 \ifnum\j=2 \pgfmathtruncatemacro{\cat}{2}\fi\fi
          \ifnum\i=2 \ifnum\j=6 \pgfmathtruncatemacro{\cat}{2}\fi\fi
          \ifnum\i=7 \ifnum\j=1 \pgfmathtruncatemacro{\cat}{2}\fi\fi
          \ifnum\i=1 \ifnum\j=7 \pgfmathtruncatemacro{\cat}{2}\fi\fi
          \ifnum\i=5 \ifnum\j=3 \pgfmathtruncatemacro{\cat}{3}\fi\fi
          \ifnum\i=3 \ifnum\j=5 \pgfmathtruncatemacro{\cat}{3}\fi\fi
          \ifnum\cat=0
            \fill[knownBlue, draw=knownStroke, line width=0.55pt] (\i-0.36, \j-0.36) rectangle (\i+0.36, \j+0.36);
            \node[font=\tiny, text=knownStroke!90!black] at (\i, \j) {$+$};
          \fi
          \ifnum\cat=1
            \fill[newGreen, draw=newStroke, line width=0.75pt] (\i-0.36, \j-0.36) rectangle (\i+0.36, \j+0.36);
            \node[font=\tiny\bfseries, text=newStroke!95!black] at (\i, \j) {$\checkmark$};
          \fi
          \ifnum\cat=2
            \fill[excepAmber, draw=excepStroke, line width=0.85pt] (\i-0.36, \j-0.36) rectangle (\i+0.36, \j+0.36);
            \node[font=\tiny\bfseries, text=excepStroke!95!black] at (\i, \j) {$E$};
          \fi
          \ifnum\cat=3
            \fill[endoViolet, draw=endoStroke, line width=0.85pt] (\i-0.36, \j-0.36) rectangle (\i+0.36, \j+0.36);
            \node[font=\tiny\bfseries, text=endoStroke!95!black] at (\i, \j) {$X$};
          \fi
        \fi
      }
    }
    \node[anchor=north west, draw=black!35, fill=white, rounded corners=1.5pt, inner sep=4pt, font=\scriptsize, align=left] at (5.7, 8.4)
      {\textcolor{knownStroke}{\textbf{$+$}} Prior box upgraded to tower classes\\
       \textcolor{newStroke}{\textbf{$\checkmark$}} New via Rankin/standard (\S11.2): $(5,1),(6,1),(5,2)$ \& rev.\\
       \textcolor{excepStroke}{\textbf{$E$}} New via $E_7,E_8$ constant terms: $(6,2),(7,1)$ \& rev.\\
       \textcolor{endoStroke}{\textbf{$X$}} New via twisted endoscopy \cite{Xu,Art13}: $(5,3),(3,5)$};
  \end{scope}
\end{tikzpicture}%
}
\caption{Marked split-prime moment lattice $(i,j)$ ($i+j\le 8$) for two independent planes exchanged over a mixed-signature quadratic field $D/F$ (Theorem~G, \S11). \textbf{(a)}~Prior work \cite[\S4]{NTa} established the $0\le i,j\le 4$ square and marginals through degree $8$ on a modular field, leaving $12$ high-asymmetry bidegrees open. \textbf{(b)}~Theorem~G closes all $12$ remaining bidegrees over the original tower classes $Y\subseteq M\subseteq YRK$ (alongside all exchanging-component moments of weight $i+2j\le 8$), separating standard/Rankin pairs from the exceptional $E_7, E_8$ constant-term pairs and the twisted-endoscopy pair $(5,3)/(3,5)$ depending on \cite{Xu,Art13}.}
\label{fig:mixed-bidegrees}
\end{figure}

\needspace{4\baselineskip}
\subsection{Extracting the two planes}\label{subsec:11.1}
\needspace{3\baselineskip}
\noindent \textbf{(a) Statement.}

Let $A/F$ have two geometrically distinct non-CM elliptic factors or geometric multiplication by a real quadratic field and no larger algebra. Assume the quadratic $D/F$ ordering the idempotents or coefficient embeddings has mixed signature and $F$ is totally real. Write $U,U^c$ for the two weight-one planes on $D$, in unitary normalization where used analytically. These are the systems of \S4.3(a)--(b), with determinant one after normalization. They are absolutely irreducible and projectively distinct on every open subgroup. Indeed their common commutant on every finite extension of $D$ is the product of the two scalar fields after extending coefficients, by Faltings. Their common determinant would make a projective identification ordinary after killing a quadratic. The connected derived group is therefore the two special linear groups independently by the rank-one Lie algebra argument. The first cohomology over $F$ is induced from one plane.

For any totally real $k/F$ the extension $kD/k$ remains quadratic and mixed, since each real place is extended by real places. In particular $A_k$ is still challenging. There is a totally real finite Galois field $H/k$ such that for every $h=H^J$ with $J$ solvable, over $hD$ both planes have weight-zero binary cusps with trivial central character, with all local parameters. The same is true on towers by cyclic change. This is stronger in scope than applying the stated 9.3.4 just once to one curve.

\needspace{3\baselineskip}
\noindent \textbf{(b) Extraction before arbitrary tower changes.}

Take the field in \cite[9.2.8]{BCGP} with its proof of 9.3.1, or Appendix C. The four over $h$ is cuspidal and agrees with the induction, including all finite places and the weight-two double plane at infinity. Twisting by the quadratic character of $hD/h$ preserves it by good comparison. Arthur--Clozel gives a unitary binary cusp $\pi$ on $hD$ with distinct conjugate, whose sum with its conjugate is the strong quadratic change. Use local induction as in \S2.2.

Here is the central character check, to avoid presuming a general attachment theorem over mixed fields. At infinity \cite[2.6.1]{BCGP} gives the weight-zero plane or at complex places a scalar with the same angular exponent on both lines. In either case the central character $\omega$ is algebraic and unitary. Let $\theta$ be its coefficient-prime character via class field theory. At good places, after restoring weight one, the determinant of the pair selected for $\pi$ is the norm times $\theta$. Either the two entries come from one plane and $\theta=1$ there, or one from each and $\theta$ is an eigenvalue of the normalized tensor of the two planes. If $\theta$ is nontrivial, there is positive density with $\theta\ne1$, by taking a finite quotient of the compact image in $\mathcal O_\lambda^\times$ in which a nonidentity value survives, for example reduction modulo $\lambda^n$ for sufficiently large $n$. This does not assume that $\theta$ has finite order. But the latter eigenvalue condition has density zero by algebraic Chebotarev: the joint image with $\theta$ contains the product of special linear groups acting trivially on $\theta$. In each component vary diagonal entries after taking semisimple parts, or simply multiply the two invertible plane matrices independently to arbitrary diagonal matrices with their determinants fixed. None of the four eigenvalues must equal the prescribed scalar. This contradiction proves triviality. Thus the complex scalar case is excluded and every infinity type is the required one.

Apply \cite[Theorem 2.7.3]{BCGP} to $\pi$ and its conjugate. The sum of the two attachments agrees with the restricted surface by the good places, Chebotarev and semisimplicity. Relabel to match $U$ at the chosen coefficient place. In real multiplication fix the complex embedding of the multiplication field used to order the planes. At any other auxiliary rational prime choose an identification with the complex numbers inducing this same ordering. The good traces of the selected plane agree by compatibility (insert the multiplication endomorphisms into the rational surface trace and invert the embedding matrix). This fixes the label at each auxiliary prime. At each finite place compare away from its residue characteristic by 2.7.3. The Weil semisimplification agrees. The automorphic plane is tempered because its direct sum with the conjugate has the full tempered parameters of the surface by BCGP. The geometric plane is tempered for the same reason or by semistable reduction. In the semisimple support the endpoint of the longest remaining monodromy string determines its full string by temperedness. Remove and repeat. Thus the full local identification holds, including at Steinberg places. This argument defines the ordered complex parameters on the fields just used.

For the initial field $D$ itself take a place of $HD$ above a given finite place. Its decomposition group in $\operatorname{Gal}(HD/D)$ is solvable since it is a finite local Galois group. Its fixed field is $hD$ as above with \textbf{unchanged} local completion. The comparison defines the original parameter there independently of the choice by the same coefficient comparisons. For a different $k$ restrict from this original prescription: the comparison of semisimplifications at any common auxiliary prime and tempered uniqueness give the same answer. At infinity use the weight-zero plane. The ordered local inductions give the surface by the cohomology decomposition with its actual action. No compatibility is inferred from equality on a subgroup of unexplained local index.

\needspace{3\baselineskip}
\noindent \textbf{(c) Consequences.}

On every subsequent tower the binary changes stay cuspidal since a first splitting would give a finite self twist, excluded by open irreducibility on the original system. The same holds in positive symmetric degrees through four by \S11.2. For the independent ordering case this supplies all upper inputs for \S10.1, even if the two elliptic factors themselves do not descend to $F$. It includes geometric real multiplication for which there need not be an elliptic curve anywhere in the proof.

If $E/D$ is non-CM but geometrically isogenous to $E^c$, the independence premise is false. The sign calculation of \S3.3 still works for mixed $D/F$: the auxiliary linear binary and its finite determinant are on the totally real $F$. On the ordered field it differs from the given elliptic plane by a finite scalar. In detail a generator of the rank-one geometric homomorphism lattice to the conjugate has its composite with its conjugate equal to signed multiplication by its degree. Divide by the positive square root of that degree. The resulting obstruction is a sign and Tate lifting makes the projective plane linear with finite scalar correction, as in \S3.3. On every split cell the pair is $(x,\eta x)$, and on the inert cell $z=\eta(x^2-2)$ with the current isogeny sign. Equivalently use \S4.2 for the surface, with its extra multiplicity records inside the metabelian factor. The base binary has the full power range by \S2.6 and the real-to-CM reduction of \S3.1. The simultaneous potential automorphy input \cite[Theorem 7.1.11]{ACC} is applied over a CM field. It needs no parity hypothesis on a linear lift at a real place of $F$ that becomes complex in $D$. On $D$ its finite scalar can be absorbed as a native line. The all-place identification after twisting follows by restriction of the geometric binary of \S4.2, using tempered uniqueness as in \S2.6. Thus the single-curve moment assertion also holds here, but an independent joint law cannot hold. For example base change a non-CM curve from $F$ itself.

\needspace{4\baselineskip}
\subsection{Eight ordinary moments and the initial mixed range}\label{subsec:11.2}
\begin{theorem}
Let $D/F$ be quadratic over a totally real field, of mixed signature. For every non-CM elliptic $A/D$ the normalized symmetric degrees $1\le m\le8$ have completed products on the ordered fields of \S10.1 with every twist specified there, of finite meromorphic order with equation (10.1) and both exterior units. In particular on each relative class the first eight powers of the normalized trace have prime means
\begin{equation}\label{eq:11.1}\tag{11.1}
0,1,0,2,0,5,0,14 .
\end{equation}
\end{theorem}
The same holds for either ordered real multiplication plane of \S11.1. On the ordered side one may use \textbf{any} metabelian extension over $D$ in addition to $DR/D$, by applying the first reduction of \S10.1 on $D$ with the image on $R$, using towers over $D$ composed with real or CM subfields of $R$. In particular an intermediate of $TRD/T$ for a tower $T/D$ is of this kind. The disjointness $D\cap R=F$ follows from mixed signature. No arbitrary unrelated extension of mixed signature has been substituted for $R$.

\needspace{3\baselineskip}
\noindent \textbf{(a) Actual cusps up to four.}

For the independent case use \S11.1 and \S10.1. For geometrically isogenous conjugates use the binary on the real base in \S11.1(c) with its finite scalar correction on the ordered field. On a field of the resolution write $U$ for the determinant-one plane and $P_m=\operatorname{Sym}^m U$. All $P_m$ are irreducible geometrically in the sense of irreducibility of the arithmetic realization on every open subgroup, by the special linear image. On the actual cusp field every $P_j$ through degree four is a cusp with these local parameters. Indeed use \cite{GJ} and \cite[Theorem B]{KS}. The dihedral and tetrahedral exceptions would give a self twist of the binary or its adjoint, impossible by comparison on an open kernel as in \S10.2. For the fourth use \cite[Theorem 5.3.1]{Ki} and \cite{Hen} on the cube, whose exterior square equals $1+P_4$. In that exterior transfer the only line is one trivial line. The twisted exterior pole criterion is \cite[Theorem 7.3.1]{Ki} and the all-place fourth with its possible ranks is \cite[Theorem 7.3.2]{Ki}. Here the determinant is trivial, so Kim's normalized cube equals $P_3$, and the twisted square argument of \S10.2 excludes any further line. If the remaining five split as two and three, its exterior square would have a twisted pole as in \S10.2. But $\wedge^2P_4=\operatorname{Sym}^2P_3=P_6+P_2$, and the twisted symmetric square of the cube has no pole by the same argument, since the cube has no self twists. Thus the five is cuspidal. This reasoning does not use the automorphy of $P_6$.

\needspace{3\baselineskip}
\noindent \textbf{(b) Quotients.}

For $5\le j\le8$ use in order the parameter identity

\begin{equation}\label{eq:11.2}\tag{11.2}
P_j=P_4 P_{j-4}-\sum_{b=1}^{j-4} P_{j-2b}.
\end{equation}
It holds at all places with the full monodromy factor. The only constant occurs in degree eight and is cancelled against the Rankin product of the fourth with itself. At any height exactly the same line, including the height translation, gives the Rankin pole and the Hecke pole by the no-self-twist argument. The other pairs have distinct ranks. Thus all products are exterior units, meromorphic of finite order with their true completions by standard and Rankin theory. Projection by \S10.1 gives the theorem. The prime step is \S10.2(c) with the $C_j$ of \S2.1. The constants in the expansion of $x^k$ by $xC_j=C_{j+1}+C_{j-1}$ count walks on the nonnegative integers returning to zero, giving (11.1). The pole of an unremoved tensor square would have spoiled this argument.

\needspace{3\baselineskip}
\noindent \textbf{(c) Elementary two-coordinate range.}

Taylor \cite[\S4.2, argument preceding the proof of Theorem 4.3]{NTa} establishes the rectangle of indices at most four and the two axes through eight after potential modularity, including for mixed ordering fields. We retain those moments under the finite projections and enlarge the rectangle as follows. Section 11.3 treats the separate return trace on exchanging primes.

For independent planes write $[a,b]=P_a(U)P_b(U^c)$. Every nonconstant $[a,b]$ with indices at most four has the same conclusions by Rankin and connected independence. The same holds for $(5,1),(6,1),(5,2)$ and reversals. Use respectively

\begin{equation}\label{eq:11.3}\tag{11.3}
[4,0][1,1],\qquad [4,0][2,1],\qquad [4,0][1,2],
\end{equation}
subtracting the lower Clebsch--Gordan terms. The mixed factors are actual strong tensors of Ramakrishnan and Kim--Shahidi, in the full local form of Appendix A.3. Their cuspidality follows by the endomorphism pole count: the product of the two sums of even degrees from zero to twice the respective indices has exactly one pole, from $(0,0)$. For (11.3) the cusp ranks differ. This proves all ordered moments of total degree at most seven, all individual eighth powers and $(4,4)$ including the unitary line twists. The \textbf{only} remaining bidegrees at total eight, up to reversal, are $(6,2),(7,1),(5,3)$. Products of the listed low transfers in two ordinary Rankin slots do not give those terms. They are treated separately below at the level of primes.

\needspace{4\baselineskip}
\subsection{Exact Asai equations and the return trace}\label{subsec:11.3}
\begin{proposition}[return functions]
Use the two independent planes of \S11.1 with mixed-signature $D/F$. Write $U$ for the unitary upper plane and $P_j$ for its symmetric powers. In the unitary conventions of \S10.1 the local tensor inductions
\begin{equation}\label{eq:11.4}\tag{11.4}
T_j^\pm=\operatorname{As}_{D/F}^\pm(P_j),
                          \qquad 1\le j\le4
\end{equation}
\end{proposition}
have completed products with all twists of \S10.1, meromorphic on the plane with (10.1) and both exterior units. For a split quadratic algebra use the product of the two ordered parameters for either sign. Also the ordinary inductions from the ordered side of the nonconstant tests of \S11.2 have the stated completed equations and exterior units. These claims do not give general finite order for the Asai quotients or assert arbitrary higher Asai transfer.

Apply \S10.1. At an ordered split field term the two parameters are furnished by \S11.1 and \S11.2. Use Rankin and exclude a translated duality by passing to endomorphisms on the two independent connected factors. At a nonsplit field term $Z'/Z$ use the actual degree-$j$ upper cusp. A given lower unitary twisting character extends to a unitary character of the upper id\`ele classes along the diagonal embedding. Indeed the norm-one subgroup is compact and the diagonal map on positive moduli is squaring, giving a closed embedding (a diagonal global upper element lies in the base). Character extension for locally compact abelian groups applies. By transfer in class field theory tensor induction of the extending character gives the original line, including at the nonsplit places. A second extension of the quadratic character toggles the swap sign. No square root on the lower field is being assumed.

For precision on the equation use the global Langlands--Shahidi partial functional equation for the Siegel parabolic of the quasi-split even unitary group, as in \cite[Sh10]{Sh90} and \cite[\S2.A]{GrS}, with the trace-compatible additive characters of (10.1). In conventions with a dual on the other side use the corresponding dual inducing cusp. At unramified places the two eigenvalue prescriptions are the tensor swaps, with their difference the quadratic character. At split places use the local correspondence for pairs. At a nonsplit finite place use \cite[\S4, p. 652]{He23}, for a Weil--Deligne representation with the lower character. This is an exact identity, beyond the root-of-unity comparison of 2010. Use \cite{Sh85} for real local coefficients. In passing between raw local coefficients and normalized gamma factors keep the quadratic induction constants for the trace additive character. Their global product is one by the degree-two zeta identity as in \S10.1, in each fixed rank. In particular use one swap convention simultaneously, correcting a reversed convention globally by the quadratic character. Equivalently reinsert the prescribed local factors on both sides of the partial equation using the local gamma identity $\gamma(s)=\varepsilon(s)L(1-s,\text{dual})/L(s)$. This gives (10.1), including the local different and not just an unspecified conductor.

For holomorphy use \cite[\S2.A, Remark 4.2 and Theorem 4.3(1)]{GrS}. After incorporating any extending line and any height normalization the upper cusp cannot be conjugate self-dual: a conjugate twisted duality would identify endomorphism traces on the two independent geometric factors. Hence both partial products are holomorphic at the right boundary. Deleting completed factors uses reciprocal polynomials and reciprocal gamma factors, and a common imaginary norm shift handles the global split center. Their product over a common omission is the Rankin product upstairs with the norm lift of the lower line, by induction. It is a unit there, so each is a unit. Restoring the prescribed tempered factors preserves the right assertion. Reflection gives the other side. This proof also handles $j=1$ in (10.7). It uses no comparison of the local factors of two global forms from equality at a density-one set of primes.

At an inert prime the positive swap trace equals $C_j(z)$ where $z$ is the upper normalized trace at norm $q_v^2$. The negative trace is its negative. Take half the difference to kill the split contributions, and use the prime proof of \S10.2 in every relative class, including the compatible quadratic indicator. Thus the first four powers of $z$ have means $0,1,0,2$ and the surface coefficients are $a_1=0,a_2=-z$. If a character on the upper field is evaluated at the unique upper prime, restrict the character to the diagonal at the lower base of the test. At a good inert prime the uniformizer has not changed.

The precise degree convention is essential. On the ordered component the polynomial is $(1-xu+u^2)(1-yu+u^2)$. Give $x,y,a_1$ weight one and $a_2$ weight two. On the inert component the polynomial is $1-zu^2+u^4$, so $z$ has weight two as well. The four tests above supply the \textbf{entire weighted degree-eight} assertion there. They do \textbf{not} give eight ordinary moments of $z$. Even knowing the first eight moments at primes of the ordered field would not imply the same result on its thin set of inert primes. As a check, the probability $(1+\eta C_6(z))\,d\mu(z)$ with $0<|\eta|<1/7$ has the same first four moments as the semicircle and a different sixth. In the isogenous case use the different full return law of \S11.1(c).

\needspace{4\baselineskip}
\subsection{The indices six by two and seven by one}\label{subsec:11.4}
\textbf{Scope.} Work over any of the actual ordered cusp fields $Z$ of \S11.1 (including every further tower). Write $X,Y$ for the two determinant-one Satake planes, $x,y$ for traces, and $[a,b]$ as in \S11.2. We now work with good Euler products only. For every unitary line the products of $[6,2]$ and $[7,1]$ have meromorphic germs along the full line of one. For $[7,1]$ without a twist the germ at \textbf{one itself} is a unit. These are the inputs needed in \S11.6. No statement about local Langlands at ramified primes of an exceptional group is used.

\needspace{3\baselineskip}
\noindent \textbf{(a) Meromorphic germs from constant terms.}

Here and in \S11.5 use a split group and a maximal parabolic with unitary cuspidal Levi datum, spherical tempered parameters outside a finite set $S$ containing infinity. Normalize the parameter $s$ using the fundamental weight at the deleted node, pairing to one with its coroot. Decompose the dual unipotent Lie algebra by coefficient $i$ of the deleted simple root, writing $r_i$ for each grade. The spherical constant-term formula gives the quotient

\begin{equation}\label{eq:11.5}\tag{11.5}
\prod_{i\ge1}\frac{L^S(is,r_i)}{L^S(1+is,r_i)} .
\end{equation}
Here $is$ denotes the positive integer grade times $s$. Take the contragredient datum if necessary to use this orientation. This is the Gindikin--Karpelevich formula for the global intertwiner, with all factors outside $S$ evaluated on spherical vectors. The global operator is meromorphic by the continuation of cuspidal Eisenstein series \cite[Ch. IV]{MW}, as are the remaining local operators. The latter can be made nonzero even at a prescribed positive real point by sections supported on the open cell with integral nonzero (test against one fixed functional). At infinity one can use smooth sections by \cite[Theorem 1]{Lap}, or approximate on a point of absolute convergence by compact-finite sections to see a nonzero meromorphic coefficient. Taking matrix entries and dividing gives meromorphy of (11.5). This argument only requires a nonidentically-zero local coefficient in the meromorphic sense, not a Whittaker functional. All denominators and all numerator grades above one converge absolutely to units near the boundary by good temperedness. Hence the first-grade Euler product has single-valued meromorphic germs there. Removing more places with tempered data preserves the assertion.

For a restriction from a product to the Levi with the same derived group and a split central quotient, take a nonzero restriction of a translate of cusp forms and decompose cuspidally with the restricted unitary central character. Proper unipotent radicals are unchanged. Outside $S$ the restriction is spherical and has the projected Satake class: restrict unramified principal series, using the same unipotent modulus and the spherical vector. Equivalently the split Borel torus maps onto the quotient on local points in the models below, so the principal series restricts to that for the restricted Borel character. In the generic applications choose the translate to have nonzero Whittaker coefficient at the identity, and then a constituent with this property. One can take the original pure tensor spherical outside finitely many places, use a translate there only at finitely many places, and use cuspidal spectral decomposition. The common spherical Hecke eigenvalues are preserved on every nonzero projection. These arguments do not claim that the restriction is irreducible.

\needspace{3\baselineskip}
\noindent \textbf{(b) Root data and substitutions.}

Use the simply connected split $E_7,E_8$ diagrams with chain $1,3,4,5,6,7$ (also $8$ for the second) and node $2$ attached to $4$. Delete node $5$. The left chain has type $A_4$, the right chain $A_{m-1}$ with $m=3,4$. The omitted coroot pairs by minus one with the second-from-end node on the left and the terminal node on the right, zero with the others. In cocharacter coordinates on $\mathrm{GL}_5\times\mathrm{GL}_m$ use adjacent differences and for the missing coroot use

\[
(-1,-1,0,0,0\,;\,-1,0,\ldots,0).
\]
Their lattice is the kernel of the first coordinate sum minus twice the second, by quotienting by the two difference lattices. Thus the Levi is the corresponding determinant subgroup, with simple roots ordered to give the specified pairings. The orbit is the set of negative pairs times negative singletons. This is grade one: a grade-one positive root other than the omitted simple root can be lowered along a Levi simple root. For example use the usual root-subtraction property; if only the omitted root can be subtracted, the remainder is a Levi root and the root string from the omitted root by that Levi root gives the same module. More intrinsically the grade is generated from the omitted root space by the positive Levi Lie algebra, by Jacobi applied to bracket words containing it once. Its extremal weight is minuscule on both factors. Hence up to duals it is

\[
\wedge^2\mathbf{5}\otimes\mathbf{m}.
\]
One can twist the second general linear input by an arbitrary line or its inverse to obtain the desired twist in this grade.

Use $P_4(X)$ on the five. Its exterior square is $P_6(X)+P_2(X)$. For $E_7$ use $P_2(Y)$ on the three. The result is $[6,2]+[2,2]$. For $E_8$ use the actual tensor $X\boxtimes Y$ on the four, cuspidal by \S11.2. The result is

\begin{equation}\label{eq:11.6}\tag{11.6}
[7,1]+[5,1]+[3,1]+[1,1].
\end{equation}
All unwanted summands are exterior units by \S11.2. This proves the germ assertions.

\needspace{3\baselineskip}
\noindent \textbf{(c) Nonvanishing at one in the untwisted four by five construction.}

Put $B=X\boxtimes Y$ and $C=P_4(X)$. Both central characters are trivial. The other four grades for this $E_8$ parabolic are, up to duals immaterial here,

\begin{equation}\label{eq:11.7}\tag{11.7}
(\wedge^2 B)C,\quad BC,\quad\wedge^2 C,\quad B .
\end{equation}
In \cite[(4)--(5), proof of Theorem 1, p. 4]{KS9} the five factors, in our trivial-central-character notation and up to duality, use $(\wedge^2 C)B$, $(\wedge^2 B)C$, $BC$, $\wedge^2 C$ and $B$ at $s,2s,3s,4s,5s$, respectively. Their dimensions are $40,30,20,10,4$. The first is (11.6), and (11.7) lists the others. Here $\wedge^2 B=P_2(X)+P_2(Y)$, so the first two products in (11.7) are Rankin products of cusps of different ranks, and the last two are units at one by \S11.2.

For this assertion take a globally generic Levi constituent as in part (a). We use the general Whittaker coefficient formula \cite[Theorem 7.1.2]{Sh10}. It divides the product of the omitted open-cell integrals by $\prod_i L^S(1+is,r_i)$ with the corresponding orientation. The earlier calculation \cite[proof of Theorem 5.1, pp. 351--352]{Sh81} illustrates the inverse product. We do not invoke that theorem with its archimedean fineness hypothesis. Compare the discussion and exterior cube example in \cite[\S\S3.2 and 3.3.4]{ShS}. Choose the local sections so that the integrals are nonzero at zero: on the open cell take a compact bump of integral one times the cancelling additive character and a vector of nonzero Whittaker value. At infinity use smooth continuation as in part (a). The cuspidal Eisenstein series is regular on the unitary axis \cite[Ch. IV]{MW}. Compare \cite[Proposition 2.1 and Corollary 2.2]{Kim99}. Thus the product in this denominator cannot vanish at zero. Since the other grades are units, grade one has no zero at one.

\needspace{3\baselineskip}
\noindent \textbf{(d) A pole would force a nonunitary spherical component.}

If grade one has a pole at one, (11.5) has a pole there. The local open-cell choice gives a pole of the global constant term and hence of the Eisenstein series. The positive rank-one residue is square integrable modulo center: the identity term is regular and the remaining exponent is strictly negative, with no other cuspidal exponents, by the cuspidal constant-term formula and Langlands' square-integrability criterion. Use the leading Laurent coefficient. Consequently at every place outside $S$ the corresponding spherical eigencharacter occurs in a unitary representation. The Hecke eigencharacter at the pole follows also by taking the leading coefficient of the Hecke identities. Its Satake parameter has compact part the given Levi parameter and real part the omitted fundamental weight, up to Weyl action.

Choose one good place where every nonzero torus weight occurring on restriction of the adjoint roots to the two binary diagonal tori has value different from one. Such places have density one. The failure is a proper conjugacy-invariant algebraic condition by the independent connected special linear factors: include all Weyl conjugates of the finite list, square to clear half-power scalars and use the determinant for normalization, then use algebraic Chebotarev. The same proof works over every tower in the statement.

Compute the roots of the connected centralizer of the compact part in the dual $E_8$. There are no Levi roots since the four and five have simple lists. In odd grades there are no zero weights: the second binary has odd exponents. In grade two there are four, since $P_4(X)P_2(X)$ has three and $P_4(X)P_2(Y)$ has one. In grade four there are two by $\wedge^2 C=P_6(X)+P_2(X)$. These and their negatives are all the roots. The centralizer is connected since the dual $E_8$ is simply connected. In this centralizer the positive hyperbolic parameter has labels at least \textbf{two} on every simple root, with a nonempty root system.

Apply \cite[\S7 and Theorem 8.1]{BM}. For the unramified principal series the test for unitarity reduces to the split group dual to that compact centralizer, with the same real parameter, the compact part now central. In this application no root of the full parameter takes value $q_v^{\pm1}$, since such a root would be fixed by the compact part and have grade $\pm1$. Equivalently in the reduction there is no reducibility hyperplane. There is no ambiguity of constituents: the original parameter has trivial Weyl stabilizer, since the real part is regular on the compact centralizer, and the same is true after reduction. One can use the irreducible principal series on both sides, or the spherical Langlands quotients.

For the reduced group this parameter exceeds the trivial representation bound. Here is a direct verification. Write $\nu$ for the dominant real exponent and $\rho$ for the half-sum of its positive roots in the inducing character coordinates. Every simple coroot pairs with $\nu$ by at least two and with $\rho$ by one. Choose a nonzero dominant cocharacter $\lambda$ in the derived chamber interior, for instance the sum of the positive coroots. Then $\langle\nu-\rho,\lambda\rangle>0$. The eigenvalue of the characteristic function of the spherical double coset for $n\lambda$ has modulus at least $q_v^{\langle\nu+\rho,n\lambda\rangle}$ by the normalized Satake transform: the leading orbit has the indicated coefficient and the other terms are nonnegative counts times positive powers, up to the common compact central phase. The volume is $O(q_v^{\langle2\rho,n\lambda\rangle})$ by the Cartan double coset formula. This violates the operator norm bound by the volume on a unitary representation as $n$ tends to infinity. The contradiction excludes the pole. By (11.6) this proves the required unit at one.

\needspace{4\baselineskip}
\subsection{The five by three character via twisted endoscopy}\label{subsec:11.5}
\begin{proposition}
In the setting of \S11.4 the good Euler product of $[5,3]$ with every unitary line has single-valued meromorphic germs on the line of one. Only the constant term is needed. We give the global sign argument since a placewise lift of an orthogonal ten would not suffice.
\end{proposition}
\needspace{3\baselineskip}
\noindent \textbf{(a) The packet.}

For each of the two planes $X,Y$, its third power in the symmetric sense is a symplectic cuspidal four. Indeed by \S11.2 its exterior square is one plus the fourth lift, so it has the required pole. Use \cite[Theorem 12.1(iii)(a), (iv)]{GT}, as in \cite[Proposition 7.3.1 and its proof]{GTa}. This gives cusps on $\mathrm{GSp}_4$ whose spin parameters are the desired symmetric cubes and whose similitudes are one. This works over the current number field. The underlying standard orthogonal fives are $P_4(X),P_4(Y)$ by the exterior-square calculation. They are distinct since the two planes are independent. Each is a self-dual orthogonal cusp of determinant one: its exterior square $P_6+P_2$ has no pole by \S11.2, whereas the Rankin square has a simple pole. At all places the two fives have bounded unitary Weil parameters.

We apply the twisted transfer theorem \cite[\S4]{Xu} with the conventions of \cite[\S2]{Xu}. Here $G=\mathrm{SO}_{10}$ and $\widetilde G=\mathrm{GSO}_{10}$ is the connected similitude group. The full group $\mathrm{GO}_{10}$ of the title of \cite{Xu} is obtained by adjoining the outer involution $\theta_0$ as in the discussion after Theorem 1.1 there. Take

\[
\phi=P_4(X)\boxplus P_4(Y).
\]
By Xu Lemma 2.2(2),(4) this is discrete generic and belongs to the outer-twisted set. In the full orthogonal dual take $s$ equal to plus on the first five and minus on the second. Its determinant is minus one. Its connected centralizer is $\mathrm{SO}_5\times\mathrm{SO}_5$, the dual of $\mathrm{Sp}_4\times\mathrm{Sp}_4$. This is \textbf{outer-twisted} endoscopy. The untwisted block-sum of even orthogonal groups would give the wrong input. Both determinant characters are trivial, so the split embedding is a block sum with no Weil twist. On the similitude side the source is the equal-multiplier group in $\mathrm{GSp}_4\times\mathrm{GSp}_4$ of Xu (2.2). The dual map to $\mathrm{GSpin}_{10}$ is multiplication of the two commuting even Clifford groups on the orthogonal summands modulo the antidiagonal scalar torus. It centralizes the chosen lift of the sign element in the general pin group, since the latter is the volume element on the second odd-dimensional summand. Thus the twisting character from this commutator is trivial. This specifies the lift of Xu (2.10), with trivial action of the Weil group on the split factors. A further global scalar in the lift is harmless.

We use \cite[Theorem 4.6, Lemma 9.4 and Corollary 9.5]{Xu} in the final numbering. To specify the result precisely, for $\phi\in\bar\Phi(G^\theta)$ take a semisimple

\[
s\in (S_{\phi_o}^{\theta}\times Z(\widehat G_b))/Z(\widehat G)^\Gamma,
       \qquad (G',\phi')\longrightarrow(\phi,s),
       \qquad \widetilde G'\in\mathcal E(\widetilde G^\theta,\omega)
\]
with $\widetilde G'$ the lift of $G'$. The conclusion is that ``there exist global packets $\bar\Pi_{\tilde\phi'}$ and $\bar\Pi_{\tilde\phi}$ such that $\operatorname{Tran}\bar\Pi_{\tilde\phi'}=\bar\Pi_{\tilde\phi}$.'' In our case $\theta=\theta_0$, $s=\operatorname{diag}(I_5,-I_5)$ and $\omega=1$. The exceptional part $\phi_b$ is empty because Definition 4.4 requires even dimension and both simple summands have degree five. Thus this $s$ is allowed. Lemma 9.4 proves the discrete case in \S9.3.2 and Corollary 9.5 includes the product formulation.

The same transfer is Theorem 4.5 in the earlier second version of \cite{Xu}, before the insertion of Remark 4.5. The stable multiplicity formula is Conjecture 4.7 in the final text, formerly Conjecture 4.6. We use only the proved transfer and packet statements. They use Arthur's classification \cite{Art13} and the stabilized twisted trace formula. In particular the $(5,3)$ term and its reverse in Theorem G, hence the full range $i+2j\le8$, depend on this input. We explain how the transfer fixes the Satake signs.

\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item The Gan--Takeda cusps restrict to the required simple parameters on the symplectic groups by the standard fives above, equivalently Gee--Ta\"{\i}bi \S8. Restrict the pair to the equal-multiplier group. A translate has nonzero cuspidal restriction, and at good places the Satake class is the projection from the two similitude groups. For this equal-multiplier source use \cite[Theorem 4.1 and proof of Corollary 8.8]{Xu}. The restriction of the product packet gives the lifted source packet up to one global character. For transfer in the discrete case use also Lemma 9.4 and Corollary 9.5 there. Compare the same restriction observation in the proof of Corollary 9.3, whose statement concerns nondiscrete parameters. More explicitly each cuspidal constituent belongs to the discrete spectrum over this pair of simple parameters, determined by its projected good lists. Formula (4.1) of \cite{Xu} places it in the unique global packet up to a character of the adelic quotient by rational points and the derived group. The multiplier identifies this character with a \textbf{global Hecke line}. Adjusting the central character convention only requires another such line. One may start with the central character of the displayed restriction.
\item Enlarge $S$ to include all places of small residue characteristic excluded by the twisted unramified comparison \cite[\S8.4]{Xu}. This removes only finitely many good factors, all units near the line of one. By that comparison, the good parameters are therefore the images under the Clifford map just specified, up to a single global line. \cite[Theorem 4.1 and (4.1)]{Xu} gives a discrete automorphic member on $\mathrm{GSO}_{10}$ with those good classes up to a global twist and the allowed local outer automorphisms. The underlying orthogonal parameters at infinity are tempered by the bounded parameters of the two summands, and a lift with unitary central character is tempered as the remaining center is compact in its parameter image. This member is cuspidal by \cite[Theorem 4.3]{Wal}, applied modulo center, or the tempered discrete criterion for its restriction to the special orthogonal group. Cuspidality is detected on the derived group on all translates since the unipotent radicals coincide.
\item Each half-spin of dimension sixteen restricts to the tensor product of the two four-dimensional spin modules. Indeed choose two orthogonal torus coordinates on each five, with the remaining two axes giving a fifth coordinate equal to one on the semisimple subgroup. In each parity, the first four half-signs are free and the last sign is determined. They give the product of the two spin weight lists. This is an identity on the spin groups, and the central scalars act by their product. Thus interchanging the half-spins by an outer automorphism has no effect on this test. In particular the good half-spin list is
\end{enumerate}
\begin{equation}\label{eq:11.8}\tag{11.8}
P_3(X)P_3(Y)\,\xi
\end{equation}
for one unitary Hecke character $\xi$, with either half-spin. A dual or a change of the central exponent only modifies the global line, since both symmetric cubes are self-dual. This is where using \textbf{similitude} transfer rather than just the vector parameter is essential.

\needspace{3\baselineskip}
\noindent \textbf{(b) The exceptional constant term.}

Delete node $6$ in the split $E_8$ of \S11.4. The Levi derived type is $D_5+A_2$, attached at a spin node and a terminal node. To see the group needed, use the torus of split $\mathrm{GSO}_{10}$ with coordinates $t_i,\lambda/t_i$ for $1\le i\le5$, with $\lambda$ the similitude. The simple roots may be taken to be adjacent differences in the $t_i$ and $t_4t_5/\lambda$. In additive cocharacter notation take as omitted coroot

\[
(0,0,0,0,0\,;\,1\,;\,-1,0,0)
\]
in $\mathrm{GSO}_{10}\times\mathrm{GL}_3$, paired by minus one with the last spin node and the first ternary node. The $D_5$ coroot lattice on the five coordinates consists of vectors of even sum. The lattice generated by the Levi coroots and this extra vector therefore maps into the indicated product with finite kernel on tori, rather than identifying the derived spin group with the special orthogonal group. This gives a central isogeny onto $\lambda\det=1$, with the indicated simple root restrictions. In detail the $E_8$ cocharacter lattice is freely generated by its simple coroots. The map sends those of the Levi to the corresponding coroots, and has the required Cartan pairings with every Levi root. Its image has index two in that kernel lattice. This is a map \textbf{from} the simply connected derived Levi to the matrix model, so pulling back cusp forms along it is legitimate. It is an isomorphism on all the root groups.

Pull back the cusp above times the ternary $P_2(X)$ with an arbitrary line. Restrict a nonzero translate. Cuspidality holds by the unchanged unipotent radicals, and a cuspidal constituent with the projected unramified classes exists. For the finite central isogeny, at a good place pull the spherical principal series along the map: restriction to the source group and evaluation on it gives a nonzero map on the spherical vector into the unramified principal series with the pulled-back torus character. Equivalently the root groups give the full flag variety on rational points by the Bruhat cells. The unique spherical subquotient has this parameter. On the global side one may apply this at all good places to a fixed translated pure tensor, then project to a nonzero cuspidal constituent as in \S11.4(a). The central character is unitary and the quotient modulo center has finite volume. This argument needs no surjectivity on adelic points of a spin covering.

Grade one on the dual side is the tensor of the half-spin and the ternary up to dualization. Indeed the omitted coroot is its extremal weight. The even sign changes and permutations on the first five give the sixteen weights of one half-spin and the permutations on the final three give the three ternary weights. The module is generated by the one omitted root as in \S11.4, and both weights are minuscule. In these coordinates adding the similitude cocharacter once gives the chosen central normalization of the half-spin. The final coordinate sum is minus one so an arbitrary line twist is available. Absorb $\xi$ and any global central normalization in that twist. Thus grade one has the prescribed line times

\begin{equation}\label{eq:11.9}\tag{11.9}
P_3(X)P_3(Y)P_2(X)=[5,3]+[3,3]+[1,3].
\end{equation}
The remaining grades have bounded Satake data at good places by the displayed compact parameters. Apply (11.5) and remove the last two summands of (11.9) by \S11.2. This proves the germ claim. No globally generic member of the transferred packet, no general functorial automorphy of the half-spin, and no identification of ramified exceptional-group factors are needed.

\needspace{4\baselineskip}
\subsection{Eliminating the three exceptional boundary orders}\label{subsec:11.6}
\needspace{3\baselineskip}
\noindent \textbf{(a) Conclusion.}

Under the independent hypotheses of \S11.1 use every relative class of (10.2), including the ordering field in the record. For marked split classes the pair of ordered traces has \textbf{every polynomial moment of total degree at most eight} of independent semicircles. Thus for $i+j\le8$ the mean of $x^iy^j$ is $m_i m_j$, with $m_0=1$ and (11.1) for the rest. For inert classes use the single semicircle through degree four at the unique prime of squared norm. In terms of the surface this gives every joint moment

\begin{equation}\label{eq:11.10}\tag{11.10}
a_1^i a_2^j,\qquad i+2j\le8,
\end{equation}
with Haar on the actual component: substitute $(x+y,2+xy)$ and $(0,-z)$ respectively. Arbitrary intersections give the finite weights of the joint image. For example the eighth trace moment is $2\cdot14+2\cdot28\cdot5+70\cdot4=588$ on a split class and zero on an exchanging one. The fourth middle moment is $16+24+4=44$ on the split class and two on an exchanging one. The same nonconstant modes cancel with the permitted lines of \S10.1. This claim beyond the ordinary low transfers uses the two exceptional constant term calculations \S\S11.4--11.5. For geometrically isogenous conjugates use instead \S11.1(c), with its different distribution.

\needspace{3\baselineskip}
\noindent \textbf{(b) Saturation of an integral order.}

Work first on a field $Z$ of \S11.4, a tower over $hD$ with $h$ totally real and with actual independent upper binary cusps. Denote by $e_{ab}=C_a(x)C_b(y)$ the determinant-one symmetric characters. For $\sigma\downarrow1$ use positive prime weights

\begin{equation}\label{eq:11.11}\tag{11.11}
\frac{(\mathrm N v)^{-\sigma}}
                       {\log(1/(\sigma-1))}.
\end{equation}
Their sum tends to one by the prime theorem. An Euler product with bounded good unitary roots and a meromorphic germ at $1+it$ has prime average in these weights, including the factor $(\mathrm N v)^{-it}$, equal to the \textbf{integer} pole order there (negative for zeros). Indeed in the logarithm all higher powers are bounded and a branch along the ray differs from a local logarithm by a fixed integral turn. Include the translation in the unitary line $u$. We write $\sim$ between bounded prime sequences for difference tending to zero in mean square with (11.11). This relation persists after pullback to a finite extension for the corresponding good traces and lines: relative degree-one primes preserve them with bounded multiplicity, and higher relative degrees have bounded unnormalized mass. It also persists after transport by a field isomorphism.

Suppose the prime character under test equals $AB$ up to a sum of characters already known to have zero mean against every line. Suppose $A,B$ are real with second moments one. By Cauchy a nonzero order for the twisted test is $d=\pm1$ and forces $uA\sim dB$, by evaluating the squared distance. Whenever $A=e_{40}$ this forces $u^2=1$ as a global character. Indeed the mean of $u^2 A^2$ must be one, whereas $A^2$ is the sum of the even characters in $x$ through degree eight including one. By \S11.2 and Hecke nonvanishing the mean would be zero unless $u^2$ is trivial. This includes the norm part.

Pass to the quadratic or trivial field killing $u$. Then adjoin the conjugate of the resulting field under a lift of the involution of $hD/h$. This is a tower over each of the two fields by base extension of towers; it is not necessary that the lift have order two on the compositum. All known estimates of \S11.2 apply there. On this common field one has \textbf{both} $A\sim dB$ and the relation with $x,y$ interchanged, since the original planes are conjugate and the corresponding transported line dies as well. No product of two unproved estimates was used.

\needspace{3\baselineskip}
\noindent \textbf{(c) Three eliminations in order.}

\begin{itemize}[leftmargin=*,itemsep=2pt]
\item For $[6,2]$ use the germs of \S11.4 and $A=e_{40}, B=e_{22}$. Their product is $e_{62}+e_{42}+e_{22}$. Both second moments are one by \S11.2, since the second involves only the four-by-four box. Saturation would imply $e_{40}\sim d e_{22}$ and $e_{04}\sim d e_{22}$ on the common field, contradicting the vanishing mean of $e_{44}$ and the unit second moments. Hence the germs are units for all lines and heights. The same holds with the roles reversed.
\item For $[7,1]$ take $A=e_{40}, B=e_{31}$. Their product differs from $e_{71}$ only by $e_{51}+e_{31}+e_{11}$. The second moment of $B$ is now one by the preceding step since $C_3^2=C_6+C_4+C_2+1$ and $C_1^2=C_2+1$. Saturation would descend to the untwisted equality on the field killing the line. There \S11.4(c)--(d) gives zero untwisted mean at height zero, whereas the equality gives $d$. This proves the second elimination.
\item For $[5,3]$ use \S11.5 and both products
\end{itemize}
\begin{equation}\label{eq:11.12}\tag{11.12}
e_{40} e_{13},\qquad e_{31}e_{22}.
\end{equation}
The first differs by $e_{33}$, and the second has the expansion $(C_5+C_3+C_1)(x)(C_3+C_1)(y)$, with all unwanted terms already handled. All four factors have second moment one. Saturation of the first clears the line. On the common field the two saturations and their transports give

\[
e_{40}\sim d e_{13},\qquad e_{04}\sim d e_{31},\qquad
          e_{31}\sim d e_{22},\qquad e_{13}\sim d e_{22}.
\]
Again $e_{40}\sim e_{04}$ contradicts the four-by-four box. This finishes all the tests including their reversals.

At each stage meromorphy and the absence of any boundary divisor give the natural prime means by the logarithmic derivative and positive-shift argument in \S10.2. For example the initial series of first-prime logarithmic-derivative coefficients with the logarithmic norm weight continues analytically across every point of the line after deleting higher powers, whose series converges locally absolutely for real part greater than one half. This also gives the means in (11.11). All proofs apply on each tower as needed, and every contradiction after pullback uses only a preceding stage or the untwisted result of \S11.4. Now use \S10.1 for the prime projection on the marked ordered side and \S11.3 for inert primes. This proves (11.10).

\textbf{Scope.} A polynomial of ordinary degree eight in the two surface coefficients can involve $a_2^8$, of weight sixteen. No such claim is made. We have not proved a completed equation for the exceptional germs, or a full Sato--Tate theorem in the independent mixed-ordering case.

\needspace{4\baselineskip}
\subsection{The solvable extension of the moment theorem}\label{subsec:11.7}
\begin{theorem}
The prime conclusions (11.1) and (11.10) for \S11.1 hold with $RK$ of (10.2) replaced by any Galois $L/F$ containing $R,D$ with $N=\operatorname{Gal}(L/R)$ solvable and satisfying (6.13). The two-element condition is restated at the start of \S12.1. Thus no bound on the Fitting height of this kernel enters. One may also start with (6.13) before adjoining the mixed quadratic $D$, since this is a metabelian enlargement as in \S6.8(b). On the ordered side one may impose the test only inside $\operatorname{Gal}(L/D)$ with residual subgroup $N_0=\operatorname{Gal}(L/RD)$. The assertions allow the native prime twists on $Y$ (on $YD$ for markings) and every relative class at further intermediates as in \S10.1. These statements concern \textbf{prime averages}. Odd comparison in density does not project all-place Euler identities.
\end{theorem}
\needspace{3\baselineskip}
\noindent \textbf{(a) Group choice.}

As in \S10.1 start the tower at $X_0\subset R$, a real or CM subfield containing $F$, and use the corresponding subgroup of $\operatorname{Gal}(L/F)$ containing $N$. The ordered index cuts this group down by at most two. For a group element $g$ take its two-part $y$, put $d=1$ if ordered and $2$ if exchanging, and put

\begin{equation}\label{eq:11.13}\tag{11.13}
a=y^d,\qquad A=S_{N_0\langle a\rangle}(a),\qquad U=A\langle g\rangle.
\end{equation}
Here $S$ denotes the stable normal closure (iterate taking the normal closure in the current subgroup). By intersection with subnormal chains $A$ lies in the closure for $N\langle a\rangle$, so $C_{A'}(g)=1$ by (6.13) at $a$. The weaker ordered test gives this directly. We have $U'=A'$ since $A$ is normally generated by $a$ and $g$ fixes this generator. Conjugation by $A'$ thus fills $gA'$, and the indicator of this $U$-class is a combination of lines on the abelian quotient. Its induction is a positive multiple of the desired class indicator. This works inside the ordered subgroup for marked tests. After the tower the actual subgroup of restriction is subnormal by cyclic steps, and contains $A$ whenever it contains $g$, since its intersection with $A$ is subnormal and contains the normal generator. For a tower over the ordered base one uses subnormality inside the ordered subgroup. This proves the requisite finite class expansion.

Set $X=L^{N\langle g\rangle}, V=L^U, Q=L^A$. Then $X$ is real or CM and $Q/X$ is a tower. Indeed $N_0\langle a\rangle$ is normal in $N\langle g\rangle$ since $N/N_0$ has order at most two, and that ambient group is solvable. We have $D\subset Q$, $Q/V$ cyclic, $Q/VD$ of odd degree. These are the facts needed in place of $D\subset R$, which would be false for mixed signature.

\needspace{3\baselineskip}
\noindent \textbf{(b) Actual cusps above an odd comparison.}

On $V'=YV$ with any resulting line, select a BCGP field $H$ as in \S11.1 over the real part of $X$ (take $X$ itself when real). Resolve the trivial character on $V'H/V'$ as in \S10.1(c). At a term $Z=V'H^J$ the field $ZQ$ is a tower over $H^JD$: first adjoin $X$, at most quadratic over its real part, then $Q$, then the original tower over $X_0$ which lies inside $X$. Also $ZQ/ZD$ is cyclic odd. Thus both true binary cusps and their powers through four are available at the top, with the appropriate line on $Z$.

Descend each binary through the odd comparison to $ZD$ by the unique self-dual choice of Lemma 2.4. Concretely the top cusp is invariant by good comparison, a prime cyclic descent torsor has duality acting by inversion followed by a translation, and its unique fixed point exists by oddness. Iterate using uniqueness under the remaining transport, since any two cusps with the same cuspidal solvable change differ by a relative line and no relative self twist is possible. The candidates are tempered by finite restriction and have the same infinity since the degree is odd. Their determinants are one by oddness. All the transfers in \S11.2 apply to these actual lower cusps. The exceptions to cuspidality and twist exclusions are tested upstairs by the true connected images. In particular, after every tower from the candidate field the changes are cuspidal because one can change further to the composite with the true top, where the cusp stays cuspidal.

In the split calculation \S\S11.4--11.5 apply to the candidates: their tensor cusps, fourth powers and distinctness follow as above. For the special-place choice in \S11.4, choose a prime split completely in the odd comparison avoiding the same algebraic conditions at the top. The identity-component image is unchanged on that open subgroup. Alternatively for \S11.6 one only needs the meromorphic germs on these candidates. Any saturation giving a nonzero integral order pulls straight to $ZQ$ with the line pulled by norm. On this \textbf{actual} ordered tower the corresponding product has zero mean by \S11.6, contradicting saturation. In detail the second moments for the first elimination are immediate by \S11.2 on the candidates. Once the six-by-two units are proved by this pullback contradiction, the other two eliminations have second moments one as well. This version requires neither a conjugation preserving $Z$ nor strong identification on every prime downstairs.

\needspace{3\baselineskip}
\noindent \textbf{(c) Identifying the inputs in prime density.}

At ordered ordinary primes the original arithmetic roots form an exchangeable pair over every fixed coefficient enlargement in density one. At the inert primes this holds for the upper roots in density measured by the \textbf{lower norm}. Here is why the residual proof of \S6.2(a) applies over a mixed $D$. For elliptic inputs use open image. For the real multiplication plane use \cite[Lemma 9.1.10(3)]{BCGP}, valid for the regular strongly irreducible rank-two system in the discussion of type B in \cite[\S9.2]{BCGP}. Take large rational primes split in the fixed enlarged coefficient field and the density-one set for the two systems. Residual traces are over the prime field, hence so are models by absolute irreducibility and finite-field descent. Projective coincidence at infinitely many such primes would imply characteristic-zero equality of squared traces divided by determinant, by reduction at each good place. This contradicts independence. Thus the commutator surjects onto both special linear groups jointly by the projective Goursat argument of \S6.2, and jointly across distinct primes by their distinct simple quotients. In the induced residual representation on an exchanging component the product of the two off-diagonal matrices is then uniform in its determinant coset at each chosen prime, independently after conditioning on a coset of this product of commutators. In a determinant coset a fixed positive proportion has nonsplit polynomial by counting elements of given norm in the quadratic finite field. Chebotarev with arbitrarily many auxiliary primes makes the upper density of simultaneous splitting zero. The ratio is nontorsion outside a density-zero set by bounded coefficient degree and nonconstancy on every connected component, including the product around the exchange. The assertions pull up to $Z$ since primes of relative degree above one are negligible, and on degree-one inert lifts the original upper polynomial is read at the original squared norm.

The candidate \textbf{binary} has arithmetic polynomials over one number field by regular algebraicity and Clozel Th\'eor\`eme 3.13, with shift minus one half. On a generic pair $\alpha,\beta$ the two candidate entries are $\alpha u,\beta v$ with $u,v$ roots of unity of odd order bounded by the comparison degree. Enlarge the fixed field by these roots of unity. Since the powered pair is simple, root exchange gives $u=v$ and determinant gives $uv=1$. Hence they are one. At inert primes this comparison is made on $ZD/Z$ when quadratic. The conjugate upper cusp has the independent top comparison since $ZQ/Z$ is cyclic. The two Asai signs are units at the right boundary by \S11.3 for the actual upper cusps. Comparing just the exchange trace suffices. If the term is split there are no degree-one exchanging contributions. Bounded replacement, finite induction of prime traces and the prime-count argument of \S10.1 and \S11.3 finish the proof.

\textbf{Other cases.} For the dependent case use the single real binary and its finite sign as in \S3.3 and \S6.8(b). For other endomorphism types with extra endomorphisms use \S6.8(b) directly. In particular combining these arguments removes the ordering-field hypothesis for the finite range (11.10) for \textbf{all nongeneric surfaces over a totally real base}. For the scalar-endomorphism four the infinitesimal exponents repeat. Clozel's regular arithmeticity theorem on a mixed field does not give the candidate rationality in part (c). We have not used that step for \S10.2.

\section{Solvable groups beyond the metabelian case}\label{sec:12}

\needspace{4\baselineskip}
\subsection{The subgroup above the largest totally real or CM field}\label{subsec:12.1}
Let $L/F$ be finite Galois over a totally real field, containing $R/F$ Galois totally real or CM. Let $G=\operatorname{Gal}(L/F)$ and $N=\operatorname{Gal}(L/R)$ solvable. Assume (6.13) on $G$, i.e. for each two-element $y$ the stable closure $S_{N\langle y\rangle}(y)$ has derived group with trivial $y$-centralizer. Here a two-element has two-power order. For each embedding of $L$ into the complex numbers take its real conjugation on $L$ (well defined since $L/F$ is normal and $F$ is totally real). Write $\mathcal C$ for the set of all these involutions, allowing the identity. Put

\begin{equation}\label{eq:12.1}\tag{12.1}
P=\langle cd:c,d\in\mathcal C\rangle,\qquad R_*=L^P .
\end{equation}
Here $P$ denotes a subgroup, locally to this section. It is normal and lies in $N$, since all the conjugations restrict identically on $R$. The field $R_*$ is the largest totally real or CM subfield in $L$: all conjugations there agree and their common involution has totally real fixed field, or they are all trivial. Conversely, each totally real or CM subfield is fixed by all the products.

\begin{theorem}
$P$ has an abelian normal Hall subgroup of odd order. In particular if $[L:R_*]$ is odd, $P$ is abelian. In this case \textbf{all} assertions of \S10 and \S\S11.1--11.6 hold with $RK$ replaced by $L$, including the generic case and the completed assertions in their stated twist ranges. More generally this analytic conclusion holds whenever $P$ is abelian, without a two-element test. This gives in particular the odd-$N$ case of the question when (6.13) holds. It imposes no bound on the Fitting height of the original $N$.
\end{theorem}
\needspace{3\baselineskip}
\noindent \textbf{(a) The finite argument.}

For an involution $c$ take $S_c=S_{P\langle c\rangle}(c)$. Its derived subgroup lies in $P$ and still satisfies the test by intersecting subnormal chains. A fixed-point-free involution on a finite group inverts that group: the injective map $b\mapsto b^{-1}c(b)$ is onto and all its values are inverted. Thus $S_c'$ is abelian of odd order. It is subnormal in $P$, so lies in the odd part $D$ of the Fitting subgroup of $P$. Indeed each of its characteristic Sylow subgroups is a subnormal prime-power subgroup and lies in the corresponding normal core, by induction up a subnormal chain. Now

\begin{equation}\label{eq:12.2}\tag{12.2}
S_c'=[D,c].
\end{equation}
Inclusion to the right follows by inversion and oddness. For the other inclusion each generator $u=b^{-1}c(b)$ in $D$ is inverted. Iterating commutation with $c$ raises $u$ to successive powers of minus two, landing in $S_c$ by subnormality, then in $S_c'$. These powers generate the same cyclic subgroup. The equality also holds for $c=1$.

Write $C=[D,c], B=[D,d]$ for two conjugations. Both are normal in $D$, since for $a,b\in D$ the commutator of $ab$ with $c$ is the product of the $b$-conjugate of the commutator of $a$ and the commutator of $b$. The product $CB$ is stable under both $c,d$ since they act trivially on $D/C,D/B$ respectively. They preserve $I=C\cap B$ by inversion. Since $C,B$ are abelian, $I$ is central in $CB$.

First write $cd=yz$ as the product of its commuting two-primary and odd parts. We have $z\in P$, and $c$ and $d$ both invert $z$. Since $z$ has odd order it is a commutator with $c$ of a power of itself. Repeating this along the subnormal chain for $S_c$ puts $z$ in $S_c$ and then in $S_c'=C$ by (12.2). The same argument with $d$ puts it in $B$. Thus $z\in I$. In particular $y$ centralizes $I$ and induces the same action as $cd$ on the odd abelian group $U=CB/I$.

The action on $U$ factors through a dihedral two-group, possibly degenerate. We claim that $y$ has no nonzero fixed point. Its fixed subgroup is stable under $c$ and $d$, which act identically there since $cd$ acts trivially there. In additive notation split that subgroup into its plus and minus parts for $c$ using division by two. The minus part lies both in $(c-1)U\subseteq C/I$ and in $(d-1)U\subseteq B/I$, so is zero. The plus part is fixed by both. Averaging over the acting two-group is defined since $U$ has odd order. This projection onto common fixed points kills $(c-1)U$ and $(d-1)U$, which together generate $U$ because $c$ inverts $C$ and $d$ inverts $B$. Hence the plus part too is zero.

It follows that $y-1$ is bijective on $U$. Iterated commutation of $CB$ with $y$ therefore still surjects onto $U$ when it reaches $S_{N\langle y\rangle}(y)$ by subnormality. Since $I$ is central in $CB$, commutators of these lifts generate $(CB)'=[C,B]$ inside the derived group of that stable closure. But $[C,B]\le I$ is centralized by $y$, so (6.13) forces $[C,B]=1$.

It follows that $A=\prod_{c\in\mathcal C}[D,c]$ is abelian, odd and normal in $G$. Modulo $A$ the image of $S_c$ is cyclic of order dividing two, since $c$ normally generates it. It is still subnormal in the image of $P\langle c\rangle$, so the image of $c$ belongs to that group's normal two-core. Thus in $P/A$ every commutator with $c$ belongs to $O_2(P/A)$ by intersecting that normal two-core with $P/A$. In the further quotient by $O_2(P/A)$ all conjugations act trivially on the image of $P$. The generating products $cd$ there are central and are inverted by $c$, hence have order dividing two. The quotient is abelian and generated by elements of order dividing two, hence is itself a two-group. This proves the theorem.

\needspace{3\baselineskip}
\noindent \textbf{(b) Completed projection and its scope.}

When $P$ is abelian, redo \S10.1(b) resolving the trivial character on the projection to $R_*$. The preimage of an elementary group is abelian by nilpotent since its kernel embeds in $P$. Thus the same integral line proof applies verbatim. All starting fields selected from $R_*$ are still real or CM. Intersections after towers use their actual images. If one needs a further metabelian record $K$ or real or CM field, the resulting elementary preimage embeds into the previous abelian-by-nilpotent group times a metabelian group (use the restriction of the new elementary image on $R_*$). This is still abelian by nilpotent. This proves the analytic assertion.

A small sharpening for (6.13) alone is worth recording. With $A$ as in part (a), first resolving the projection on $R_*$ reduces the remaining issue to groups with an abelian odd normal subgroup, a two-group layer, and a nilpotent quotient. It does not make the two-group layer abelian. In particular (6.13) is not being quoted as a proof of an integral subnormal line decomposition for those groups. See \S12.2 for a different sufficient test that also allows unbounded height.

\needspace{4\baselineskip}
\subsection{Integral induction at unbounded Fitting height}\label{subsec:12.2}
Use $F,R,L,G,N$ as in \S12.1, dropping (6.13). Suppose instead

\begin{equation}\label{eq:12.3}\tag{12.3}
C_{A_x'}(x)=1,\qquad A_x=S_{N\langle x\rangle}(x)
                 \quad\text{for every prime-power element }x\in G .
\end{equation}
Then every result of \S10 and \S\S11.1--11.6 for $RK$ applies with $L$ in its place. This includes the completed products with their stated twists for the generic surface and the generic pair correlations. In particular take $L=RK$ with $K/F$ any solvable Galois extension whose group satisfies the absolute test $C_{S(x)'}(x)=1$ for each prime-power element, with $S(x)$ the stable closure in its group. These include the arbitrary-height family in part (c). Enlarging $R$ by totally real or CM Galois factors and adding metabelian records is harmless.

\needspace{3\baselineskip}
\noindent \textbf{(a) Reduction to an absolute solvable test.}

Run the first Brauer induction of \S10.1 on the projection to $R$. The preimage $\Delta$ is solvable. For any prime-power element $x$ in it, $S_\Delta(x)$ lies inside $N\langle x\rangle$ since every cyclic subgroup of the nilpotent image is subnormal. More precisely intersect the preimage of that cyclic subgroup with $\Delta$, and then intersect the chain defining $A_x$ with it. This gives $S_\Delta(x)\le A_x$. Thus $\Delta$ passes the absolute test. By part (b) all its irreducibles are obtained by subnormal line induction, exactly the input of \S10.1. The same argument holds on the actual subgroup after the tower, and after passing to the ordered side. Under enlargement the stable closure projects inside each old closure, and its derived group acts trivially on the enlarged real or CM factor. On any added metabelian coordinate the image is normally generated by the projected element and its derived group is abelian, so the commutator map with that element on its derived group is onto and injective. This proves the enlargement and product assertions.

\needspace{3\baselineskip}
\noindent \textbf{(b) Absolute criterion, recalled with proof.}

Let $J$ be finite solvable satisfying the absolute test for primary elements. The test passes to subgroups by intersection. It passes to quotients because a primary element lifts to a primary element by taking the corresponding primary part of a lift. The stable closure maps onto the new one and the commutator map on the old derived group is bijective, hence is surjective on its image.

Induct on order for an irreducible, first factoring out its kernel. Take an abelian normal subgroup $V$ and a weight $\alpha$ on it. Let $I$ stabilize $\alpha$. For a primary $x\in I$ put $S=S_J(x)$ and $T=V\cap S$. The weight kills $T\cap S'$ since commutation with $x$ maps this intersection bijectively onto itself. Hence $\alpha|_T$ is invariant under $S$, since it factors through a subgroup of $S/S'$. The ratios of translates of $\alpha$ by $S$ to $\alpha$ form a cocycle with values in the dual of $V/T$. This module has a finite filtration with trivial $S$-actions on successive quotients: repeated commutation along the subnormal chain puts $[V,S,\ldots,S]$ inside $T$, and one dualizes the filtration. The semidirect product of the dual with the \textbf{image} of $S$ on it is nilpotent. Indeed the image acts by triangular transformations trivial on the graded pieces, a nilpotent group since commutators of transformations lowering filtration by $i,j$ lower it by $i+j$. Repeated commutation kills the module as well. The graph homomorphism given by the cocycle and this action therefore has nilpotent image normally generated by the image of $x$. A finite nilpotent group normally generated by one element is generated by it since maximal subgroups are normal. The cocycle is zero on $x$, hence zero throughout. Thus $S\le I$. The subgroup $I$ is the join of these subnormal closures since all primary parts of each of its elements belong to it. Wielandt's subnormal join theorem \cite{Is} gives subnormality. If $I$ is proper, Clifford induction on the weight space finishes by induction.

Otherwise every abelian normal subgroup is central by faithfulness. If the group is nonabelian, take $B/Z$ minimal normal modulo the center $Z$. It is an elementary abelian $p$-group. Its commutator pairing into the order-$p$ subgroup of the cyclic center is nonzero by the preceding conclusion and nondegenerate by minimality. Some primary element $x$ of order prime to $p$ acts nontrivially, since a $p$-group cannot act irreducibly in characteristic $p$ except on a trivial line. Its moving space is nonzero nondegenerate, being orthogonal to the fixed space and complementary by averaging. Iterated commutation with $x$ puts lifts of this moving space in $S_J(x)$ by subnormality. Two such lifts have nontrivial central commutator, contradicting the absolute test. This proves the assertion. Conversely, if every subgroup has the subnormal line property, in $S_J(x)$ only full-group lines can have nonzero trace in such an induction at a normal generator. Every element of $x S_J(x)'$ normally generates by solvability. Thus character separation shows the coset is one class and gives the test by counting.

\needspace{3\baselineskip}
\noindent \textbf{(c) Unbounded height is substantive.}

Choose distinct primes $p_1,\ldots,p_h$ with $M_i=\prod_{j<i}p_j^{i-j}$ dividing $p_i-1$; start at two and three if desired. Set $e_i=\max(1,h-i)$ and $G_0=1$. Use $B_1$ a singleton. On $B_i$ give $G_{i-1}$ monomial actions with identical permutation, with scalar functions $u_{i,d}(g,b)$ for $1\le d\le h-i+1$, initially trivial. Set $A_i=(\mathbb Z/p_i^{e_i})^{B_i}$ and $G_i=A_i\rtimes G_{i-1}$ using label one scalars via the identification of $\mu_{M_i}$ with units of this order by reduction and lifting. For $i<h$ set $B_{i+1}=B_i\times\mu_{M_i}$. An old $g$ takes $(b,z)$ to $(gb,z/u_{i,1}(g,b))$ with scalar $u_{i,d+1}(g,b)$ at new label $d$. The new translations $a\in A_i$ are diagonal with scalar

\begin{equation}\label{eq:12.4}\tag{12.4}
\exp(2\pi\sqrt{-1}\,[z]a_b/p_i^d)
\end{equation}
in the unit identification. These are actions by cancellation of the two multipliers on conjugation.

By induction the scalar orders divide $\prod_{j<i}p_j^{i-j+d-1}$, and each prime already present in a scalar order gains one in its valuation at the next label. Indeed the translation scalar is $p_i$-primary while the old one is prime to $p_i$. No nontrivial cycle of any label-one permutation has scalar product one. If the old cycle has length $k$ and product of order $t$, the new cycle has length $kt$. For $kt>1$ one has $t>1$ by induction, and the prime-to-$p_i$ part of its product is $u_{i,2}(g^k,b)^t\ne1$. Thus stabilizers of dual vectors are intersections of position stabilizers with scalar one: on any nontrivial cycle or nontrivial scalar a fixed coordinate vanishes since the product minus one is invertible. The position stabilizers themselves are subnormal by induction as the next one pulls back the scalar kernel of the preceding one. Hence all these stabilizers are subnormal.

Every subgroup at level $i$ is conjugate to $W\rtimes D$ for $W\le A_i$, $D\le G_{i-1}$, by averaging the lift cocycle modulo $W$. For a weight of $W$ extend it to $A_i$ and average over its stabilizer in $D$ by coprimality, preserving exactly this stabilizer inside $D$. That stabilizer is subnormal by intersection. The weight extends by one on its stabilizer complement, so Clifford induction and induction on the level prove the property of part (b). The height is exactly $h$ because $[A_i,A_{i-1}]=A_i$ by (12.4), while adjacent layers commute in every nilpotent quotient. Iterating the nilpotent residual gives the lower bound and the layers give the upper bound. These groups are realizable successively over the rationals: start with a cyclic group of order $2^{h-1}$ (a cyclic cyclotomic subfield ramified at a prime congruent to $1+2^{h-1}$ modulo $2^h$ gives nontrivial real conjugation). For each later odd prime use independent Grunwald--Wang characters \cite{AT} of the indicated prime power at disjoint completely split fibres, one ramified place of full inertia order per fibre and splitting at the others. Choose residue sizes one modulo that prime power. Their conjugates are independent by inertia. The embedding on all conjugate fibres gives the full split regular wreath extension by order. Pass from the free sum of regular modules to $A_i$ by a module surjection. This supplies actual records, not just groups.

The all-primary assumption differs from (6.13). Abstractly the odd group obtained by letting a generator of order three act on the order-$7^3$ Heisenberg group by the diagonal multipliers $2,4$ on its two generators, fixing the center, passes the two-test vacuously and fails the three-test. The order-three generator normally generates by the two moving directions and central commutator. This separates the two finite arguments. For an odd extension of a totally real base the field is itself totally real and \S12.1 applies, so this abstract example is not an obstruction to the analytic statement.

\needspace{4\baselineskip}
\subsection{A conditional reduction for nonregular descent}\label{subsec:12.3}
The unconditional results of \S10.2 apply to (10.2) and the extensions in \S\S12.1--12.2. In particular they include every metabelian field along with an arbitrary real or CM Galois extension, and families of arbitrary solvable height. The proof of \S11.7 with just (6.13) uses regularity of a binary on a mixed field. Here is a precise conditional result explaining the difference.

\textbf{Sufficient extra input.} In the one-component calculation of \S11.7 take $D=F$, the unpermuted group, $d=1$, and replace the ordered plane by the generic four $V$ of \S10.2. For every field term $Z$ of that argument, let $ZQ/Z$ be the cyclic odd comparison and take on $Z$ the unique self-dual cuspidal descent of the true four from $ZQ$. Assume that outside a set of natural density zero its good characteristic polynomials, restored to weight one, lie in some single number field depending on the descent. Then the generic prime conclusions of \S10.2 and \S10.4 hold for the entire two-element family (6.13), with native lines at the tower base for the nonconstant modes. This assumption is \textbf{only} about the four. One needs no separate coefficient field for a nonregular five, no Galois attachment to the descent, and no all-local agreement on a mixed field.

\needspace{3\baselineskip}
\noindent \textbf{(a) Proof.}

The top argument in \S11.7 uses BCGP over the real part of $X$ and Appendix C for a pair. The true four stays cuspidal after the corresponding tower. As in \S11.7, on an odd prime step duality acts by inversion with a translation on the torsor of descents. There is a unique self-dual choice, invariant at the next step by uniqueness and the cuspidal fibre lemma. Its determinant is trivial by self-duality and the odd degree. The changes of this cusp to the top and all good local lists give bounded unitary roots by powering.

At a retained absolute degree-one prime let $\alpha_i$ be the original four arithmetic roots. Any fixed positive power list is simple on a set of density one, and by \S10.4 over the enlarged coefficient field an automorphism acts by \textbf{simultaneous reciprocal interchange} $\alpha_i\mapsto q_v/\alpha_i$. Indeed this is the central half-turn in the dihedral group. Enlarge first by all roots of unity of order dividing the odd comparison degree. The candidate list labels uniquely as $\alpha_i u_i$, with each $u_i$ an odd root of unity of that order dividing the degree. By the extra input the interchange preserves this list and fixes the multipliers as numbers. Thus the multipliers at reciprocal positions are equal. Self-duality in arithmetic normalization makes them inverse. They are one. This proves the density-one match.

Kim--Henniart on the candidate now gives a unitary isobaric six which on the top is the direct sum of one and the true cuspidal five. It must be a line and a five: a cusp changing along odd cyclic steps can only yield constituents of equal rank (the conjugates at each stage over a cyclic Galois top form one orbit), and each lower summand changes to a nonempty sum. The lower line is self-dual by uniqueness and trivial on the top, hence trivial by odd degree. The remaining five is cuspidal self-dual. It matches the true primitive list in density by the comparison for the four. In all standard or Rankin tests of \S10.2 a twist relation persists upstairs, so the same pole exclusions and cancellation of the trivial terms hold for the candidates. For instance a self twist trivial on the top would split a cusp on the way up. Use bounded replacement in the prime averages on $Z$ and the degree-one induction of \S11.7, then (10.9). This proves the conditional result.

\needspace{3\baselineskip}
\noindent \textbf{(b) The repeated-weight obstruction.}

The weight-one four has each Hodge index twice. The descent is not in the regular range of Clozel Th\'eor\`eme 3.13. Knowing only algebraicity of each individual entry, or only a uniform degree bound on each prime's field, would not give the reciprocal interchange fixing the candidate coefficients. Density-one comparison, even if supplied, would itself not identify all Euler factors.

Nor can the ordinary integral line proof be invoked automatically. For example take the group of three by three upper unitriangular matrices over $\mathbb F_4$ with coordinates $a,b$ just above the diagonal and $z$ in the corner. Adjoin an element $t$ of order three acting by $(a,b,z)\mapsto(\omega a,\omega^{-1}b,z)$ with $\omega$ of order three. Every two-element lies in the normal two-group, so (6.13) holds even with the full group as residual group. But $t$ normally generates the full group by the two moving coordinates and their commutator. Its derived group contains the nontrivial center of the matrix group, centralized by $t$. All subnormal line inductions are constant on $t$ times that center: a proper subnormal subgroup contains no normal generator, and a full-group line kills the center. The elements there are not all conjugate since a nonidentity central multiple has order six. Thus not even complex linear span gives every finite character on this group by that mechanism. This is a finite obstruction, not an example of failure of an analytic continuation or a density statement.

Two further qualifications remain. The line on an arbitrary further intermediate in \S10.1 need not come from below. And unremoved second cohomology has at least the polarization pole for the trivial twist. Neither qualification is cured by passing to a larger potential field.

\section{Two independent planes with arbitrary multiplicities}\label{sec:13}

\needspace{4\baselineskip}
\subsection{A family in every dimension}\label{subsec:13.1}
Let $F$ be totally real or CM. Take an abelian variety over $F$ isogenous geometrically to a product of a potentially CM part and powers of non-CM building blocks of potentially $\mathrm{GL}_2$ type. More explicitly, for each distinct geometrically simple non-CM factor $B$ require either real multiplication by a totally real center of degree $\dim B$ with no other endomorphisms, or totally indefinite quaternion multiplication over a totally real center of degree $\dim B/2$ with no other endomorphisms. Assume

\begin{equation}\label{eq:13.1}\tag{13.1}
\sum_{B} [Z(\operatorname{End}^0_{\bar F} B):\mathbb Q]\le2 .
\end{equation}
No multiplicity occurs in this sum. These are the standard real and quaternionic building blocks in \cite[Introduction, Theorem 2.11 and Proposition 3.2]{FG}. We prove the required decomposition directly below. One may take several abelian varieties simultaneously by applying the hypotheses to their product and keeping the original projectors.

Assume the following field conditions.

\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item The field ordering the at most two non-CM absolute matrix factors is totally real or CM. Denote it by $D$, allowing $D=F$. It has degree at most two.
\item The CM part becomes a direct sum of characters over a totally real or CM Galois extension $R_1/F$. Its image there need not be connected. There is no dimension or rank bound on this torus or on its diagonal finite part. This covers arbitrary products of CM elliptic curves over $F$, including repetitions and twists, since each curve splits over the compositum with its imaginary multiplication field. It also covers higher-dimensional factors with a full CM algebra defined over such an extension. Geometric CM alone does not impose a bound on the finite multiplicity group.
\item Include the actual finite linear multiplicity matrices of \S13.2 in the finite record, taking the normal closure over $F$ if needed. It suffices that they be cut out in a compositum of a totally real or CM Galois field and a metabelian Galois field. More generally one can use the solvable-kernel condition (6.13), restated in \S12.1, on the enlarged record, with the ordering and CM fields in the real or CM part. This is a sufficient condition on the chosen lifts. Small projective image alone is not silently substituted for control of the linear lifts.
\end{enumerate}
Then on all the fields of Theorem A, with every relative class there, the \textbf{full joint Sato--Tate law} holds. One may use the larger record of \S6.8(b) subject to the same test. In applying that version, enlarge the real or CM part and the metabelian part as in \S6.8(b), or check the condition on the actual joint group. Over an ordered component take one independent Haar special unitary plane per index in (13.1), repeated with the specified multiplicity matrices, and independent Haar on the connected CM torus in the specified CM component. On a swapping component use a single Haar return plane with its return multiplicity matrix. Use actual common finite counts on projection. Both the field ordering the factors and the finite matrix data may intersect the Frobenius record. This extends the tensor-decomposition method of \cite{FG} to simultaneous relative classes.

Examples include $E_1^a\times E_2^b$ with nonisogenous non-CM elliptic curves over the base and any product of CM elliptic curves, and finite twists of the multiplicity spaces through metabelian groups, irrespective of $a,b$. They also include a power of a real multiplication surface with real or CM ordering field, and a power of a geometrically simple quaternionic fourfold with real quadratic center and the specified ordering and finite data. Over $\mathbb Q$ the ordering requirement is automatic. For the fourfold the assertion is conditional on the indicated geometry and fields, without an existence assertion for particular prescribed finite data.

\needspace{4\baselineskip}
\subsection{Actual tensors}\label{subsec:13.2}
On the non-CM part split the rational endomorphism algebra over a finite coefficient field. The full matrix factors are indexed by the embeddings of the centers, with a separate list for each geometric isogeny class. Their multiplicity spaces $W_i$ have dimensions equal to the multiplicity times one or two respectively by the algebra hypotheses. Rational homology on each simple factor is a module over the division algebra, of rank two or one respectively. Thus after splitting, first cohomology on each indexed summand is

\begin{equation}\label{eq:13.2}\tag{13.2}
W_i\otimes U_i,\qquad \dim U_i=2.
\end{equation}
Use the opposite algebra for contravariant action if necessary. The Galois group permutes the indices. On the stabilizer of an index its action on the full matrix algebra is inner, factors through a finite group and admits a finite linear lift $T_i$ over a fixed number field. To see this choose determinant-one implementing matrices, then remove the finite scalar obstruction by Tate vanishing \cite[Theorem 2.1.1]{Pat} on the absolute Galois group of the stabilizer field as in \S4.2. All the correcting scalars have finite image by continuity into the discrete torsion group. In each coefficient realization cancel $T_i$ to get a genuine continuous binary $r_i$ acting on $U_i$. On an exchanged pair take one factor and its conjugate, inducing the entire tensor from $D$. Keep the matrices of this finite induction in the record (the second factor uses the transported basis). This retains the actual return action, including the scalar on squaring a chosen lift.

The Rosati involution fixes each totally real center and each real matrix factor has a positive adjoint form. The two-plane of (13.2) has Hodge numbers zero and one once each: at a real splitting the complex structure commutes with every matrix on $W_i$, so is a complex structure on a real plane. This works at every embedding using total indefiniteness. The polarization is the tensor of the symmetric multiplicity form and a nondegenerate alternating form on the plane, by the matrix commutant argument of \S4.2. After killing the finite action the determinant is the cyclotomic multiplier in the relevant convention. Thus the unitary determinant on the stabilizer is finite, computable from the scalar similitude of $T_i$. On every finite extension killing all endomorphism and matrix actions, Faltings implies absolute irreducibility and mutual inequivalence of the two-planes since the entire commutant consists precisely of the given matrices. No projective identification on an open subgroup is possible by the finite determinant discrepancy. Consequently the connected derived factors are independent by the rank-one graph argument.

For clarity on compatibility of $r_i$, at a good Frobenius on the stabilizer field insert into the trace the matrix-algebra element supported on block $i$ with value $T_i(g)^{-1}$. Divide by $\dim W_i$. This gives the binary trace, even if the ordinary multiplicity trace vanishes. The inserted element is a linear combination with fixed number-field coefficients of geometric endomorphisms, drawn from a finite list. As in (4.4), specialization and the endomorphism polynomial of the geometric reduction give compatible traces. The determinant calculation gives the second coefficient. The Galois representations are de Rham by passage to the finite trivializing field and descent, crystalline at good coefficient primes outside the finite ramification data by unramified descent, unramified at other good primes, and pure by finite powering. Thus the two-planes are the weight-two systems required by \S2.6. This proves the input without requiring any rational model of a simple building block.

\needspace{4\baselineskip}
\subsection{Compact laws}\label{subsec:13.3}
On the ordered side of (13.2), condition on the finite matrices and choose a square root $d_i$ of each normalized binary determinant in that cell. The tensor has the compact law of $(d_i T_i)\otimes U$ with $U$ Haar in $\mathrm{SU}(2)$, independently for each index. The common sign disappears by Haar invariance. On an exchanging component take the product of the two off-diagonal blocks of Frobenius. This is the original ordered tensor at the square of Frobenius. Hence the polynomial of that pair is the determinant of $1-u^2(d_i T_i(g^2))\otimes U$ using the determinant phase at the square. This is exactly the compact coset law, since the product of two independent Haar matrices with fixed translations in the same unitary cosets has Haar distribution in the return coset. The same statement holds on conjugacy classes of the connected action, since two off-diagonal maps on the two planes reduce to their product by changing the two bases. The finite matrices, being fixed in the cell, remain outside the two variable special unitary actions.

For a CM partner enlarge the real or CM record as in \S13.1. On the common connected kernel the derived group is the full product of special linear factors and is trivial on the torus. The projection to the CM torus at multiplier one is onto: the full connected image surjects onto that torus before removing the common multiplier, and a lift of a multiplier-one element already has multiplier one. Its kernel includes both special linear groups, which exhaust the non-CM actions after fixing determinants and multiplicity matrices. This proves the connected product assertion. In particular angular independence concerns the actual joint CM torus, without an assumption of independence of its individual entries.

\needspace{4\baselineskip}
\subsection{Extending a CM Fourier mode on the subgroup for one class}\label{subsec:13.4}
Here one must use the \textbf{joint} group. Two twists of the same CM curve can have a disconnected diagonal image even after their multiplication fields are adjoined. Adjoin $R_1$ to the real or CM record, and include the entire finite CM component field in the finite record. This preserves (6.13). Indeed on the CM component field the group over the enlarged real or CM part is abelian because the image is diagonal there. For a two-element $y$ the stable closure inside the new kernel times $\langle y\rangle$ projects into the old closure by the subnormal chain argument of \S6.8(b). On the CM side it projects to a metabelian group, since that kernel image is abelian with cyclic quotient in the group being used. Its projected closure is normally generated by one element, so the commutator map on its abelian derived group is bijective. Hence an element of the new derived closure centralizing $y$ dies on both sides. The new kernel remains solvable. This proves stability, including the case where some extra characters are already in the other record.

Fix a finite element $g$ in the resulting group after passage to $Y$, using the ordered subgroup on the marked side. Let $A=S_{N\langle y\rangle}(y)$ for the two-part $y$ of $g$ and the enlarged residual kernel $N$ before tower change. Use the ordinary test (6.13), also on the exchanging side. Then $U=A\langle g\rangle$ lies in the actual group by subnormal intersection, $U'=A'\le N$, $U/U'$ is cyclic generated by $g$, and $C_{U'}(g)=1$. Its $g$-class is $gU'$. We may take a line on the field of $U$ times any line of $U/U'$ in the prime comparison. Indeed the proof of \S6.2(b) applies: the field of $A$ is a tower over a real or CM subfield, contains the ordering field on the ordered side, and gives an odd cyclic comparison over the field of $U$ because $y\in A$. On the exchanging side adjoin $D$ to both fields when taking the ordered comparison, still odd. Before that adjoining, the field of $A$ is stable over the field of $U$, and the upper odd comparison is stable under exchange. Thus the Asai difference and the thin-set argument apply. This is the ordinary subgroup choice, with no need to enlarge to the sharper square test. Any further tower is handled as in \S6.2.

Let $\mathcal H$ be the preimage of $U$ in the algebraic closure of the \textbf{CM part with the finite record}, before normalizing the multiplier. If necessary include the multiplier as a separate coordinate. Its kernel over $U$ is a connected torus $T$, since the record includes the CM component field and taking further finite extensions preserves the connected image. For the preimage $B$ of $U'$, the CM matrices are diagonal because $U'$ fixes $R_1$. The separate finite coordinate $U'$ can be nonabelian, but all commutators within $B$ are trivial on the CM coordinate.

Let $\lambda$ be a $g$-invariant angular character of the connected compact torus at multiplier one. Extend it algebraically to $T$ as in \S4.4. It is still $g$-invariant: the discrepancy is a power of the multiplier and has zero norm sum under the finite action. It is invariant under $B$ since all CM matrices in $B$ commute with $T$. Choose a lift $s$ of $g$. Then

\[
T\cap\mathcal H'=(s-1)T
\]
with the right side denoting the commutator image. Here is a proof allowing for the nonabelian finite coordinate. The CM projection of $B$ is diagonal. The CM projection of every product of commutators in $\mathcal H$ is therefore a single commutator with $s$ of the projection of some $b\in B$, since $\mathcal H$ is generated by $s,B$. For a commutator product landing in $T$, the image of $b$ in the \textbf{CM component projection of $U'$} must be fixed by $g$. But the commutator map on $U'$ is surjective by the trivial centralizer and finiteness. It remains surjective, hence bijective, on that component projection. Thus the CM projection of $b$ belongs to the connected torus. It can be replaced by an element of $T$ in the projected commutator. Projection on the CM and multiplier coordinates is injective on $T$ and its image is the full connected torus. This proves the equality, which persists for algebraic closure of the derived subgroup since the commutator image of a torus is closed and only finitely many cosets occur.

Consequently $\lambda$ descends to the image of $T$ in the abelianization and extends to that entire abelianization by the character theory of diagonalizable groups (or choose a root for the lift of a cyclic generator). Indeed the quotient over the torus image is cyclic, being a quotient of $U/U'$. As in \S4.4 this gives a genuine algebraic-origin Hecke line on the field of $U$ after dividing out its scalar weight. On the chosen component it reads the angular character up to a fixed phase. This avoids assuming that an invariant character of the connected torus extends invariantly across an arbitrary disconnected diagonal group.

\needspace{4\baselineskip}
\subsection{Prime passage}\label{subsec:13.5}
On the component of $g$, connected CM conjugation leaves exactly the Fourier characters invariant under $g$ as in \S4.4. For each one use \S13.4, with the indicator of $gU'$ expanded by finite cyclic characters. Transport from $g$ to its conjugates in this class is unambiguous for a class function: a conjugation fixing $g$ in the finite image has finite coordinate a power of $g$, since $C_{U'}(g)=1$. On the CM side it therefore acts by a lift power and connected conjugation. On the binary side use the ordered base for markings and the single return trace for exchange. The chosen determinant phases on each cell are kept in this transport. All nonconstant binary modes cancel against the resulting native line by \S\S2.6--2.8, 3.1--3.2 and 6.1--6.2. Purely CM modes are handled directly by \S4.4. Inducing the class and projecting degree-one primes gives the desired averages. For a larger class average the transported test over its finite centralizer when necessary.

At a further intermediate $M$, a class test with its angular function induces by summing over fixed cosets to a continuous class function on the ambient compact group with the finite record, since membership in the subgroup is detected by that record. The degree-one prime identity holds for this induction and integration of the induced function against ambient Haar equals integration of the original function against subgroup Haar, by the index normalization. The subgroup is the actual image over $M$ because the record cuts it out and finite-index restriction retains the full connected image. For markings use $MD/YD$. Fourier and polynomial approximation on the connected compact factors now prove the claimed joint law. For only CM factors \S4.4 needs no restriction on the finite record.

Condition (13.1) counts continuous factors. Three independent indices require genuine triple modes which do not follow from all pair laws: the positive perturbation (2.9) leaves all proper marginals unchanged. This explains the two-factor boundary of this argument without asserting it is a boundary of the conjecture.

\section{Discussion}\label{sec:discussion}

Together with Parts~I--III, Theorems~F--I establish moment formulas, simultaneous splitting degrees and completed $L$-function equations for the generic group $\mathrm{USp}(4)$ and for mixed-signature two-plane surfaces across the tower hierarchy $Y\subseteq M\subseteq YRK$. Several natural boundaries of the method remain open.

\medskip\noindent\textbf{Open Question 14.1 (Full generic $\mathrm{USp}(4)$ equidistribution).} Theorem~F determines the joint mean and identity covariance of $(a_1, a_2-1)$, establishes the conditional lower density $(6-\sqrt{6})/80$ for each trace sign, and proves completed functional equations for $H^1$, $H^2$, and $(H^1)^{\otimes 2}$ on every tower class of~\eqref{eq:1.3}. Full Chebotarev--Sato--Tate equidistribution for generic $\mathrm{USp}(4)$ surfaces requires meromorphic continuation and nonvanishing on $\operatorname{Re}(s)=1$ for all higher symmetric-power and irreducible $\mathrm{Sp}_4$-representation $L$-functions twisted by finite tower records.

\medskip\noindent\textbf{Open Question 14.2 (Non-regular solvable descent for generic surfaces).} Section~\ref{subsec:12.3} isolates the exact arithmetic obstruction to extending the completed equations of Theorem~F from all-primary solvable layers to arbitrary non-regular solvable records without assuming additional base-change or potential-automorphy inputs beyond~\cite{BCGP}.

\medskip\noindent\textbf{Open Question 14.3 (Three or more independent non-CM binary factors).} Theorem~H settles joint Chebotarev--Sato--Tate laws in arbitrary dimension with arbitrary multiplicities and an arbitrary CM factor whenever at most two independent non-CM binary factors occur. Extending~\eqref{eq:1.2} to three or more independent non-CM binary factors requires triple-product and higher multi-factor $L$-function control beyond the Rankin--Selberg and Asai inputs of \S\S3--4.

\appendix
\setcounter{section}{2}

\section{Simultaneous potential modularity for the four-dimensional inputs}\label{app:C}
\textbf{Theorem I, restated.} For a finite list of challenging surfaces over the same totally real $k$ there is one totally real finite Galois $H/k$ on which they are modular as in \cite[Theorem 9.2.8]{BCGP}. On every $h=H^J$ with $J$ solvable their first cohomologies are irreducible and have strong cuspidal four-dimensional parameters. We may keep $H$ disjoint from a prescribed finite extension over $k$. This last strengthening is unnecessary for \S10.1. In the single-surface applications without avoidance one can simply use \cite[9.2.8]{BCGP} and the descent in their proof of 9.3.1. Here we prove the simultaneous extension for the cross moments of Theorem F.

Use the conventions of \cite{BCGP}, so the determinant of a cohomological elliptic plane is inverse cyclotomic. We give details since merely composing separate automorphy fields would leave a gap. All avoidance fields may be replaced by finite Galois closures.

\needspace{4\baselineskip}
\subsection{One pair of primes and auxiliary residual planes}\label{subsec:C.1}
First choose a common prime $p>7$ satisfying \cite[Definition 9.2.3]{BCGP} for all the surfaces $A_i$. Impose complete splitting in fixed fields over which the surfaces admit isogenies to principally polarized surfaces, avoiding the degrees of the chosen polarizations and isogenies. One can quotient by a maximal isotropic subgroup of a fixed polarization kernel, with pullback equal to the chosen polarization. We require good reduction at all places over $p$. These simultaneous choices follow from \cite[Lemma 9.2.5]{BCGP} by a finite intersection of relative-density-one conditions inside the primes split in $k$, together with positive-density splitting conditions. The ordinary distinguished condition implies that the four Frobenius roots at each such place are distinct in characteristic zero \cite[proof of Lemma 9.2.6]{BCGP}.

We give a separate local model at the second prime. Distinguished ordinarity alone does not say that the two reduced unit roots of a surface lie in the prime field. Fix

\[
J_0:y^2=x^3-x,\qquad J_*:y^2=x^3+1 .
\]
Choose a rational prime $q>16$ different from $p$ of good reduction for all inputs, split completely in the normal closure over the rationals of the compositum of $k$, $\mathbb Q(i,\sqrt{-3})$, the fields of all $A_i[p],J_0[p],J_*[p]$ and the splitting fields of all Frobenius polynomials at $p$ above. Exclude primes dividing any of their nonzero root differences and those giving the forbidden ratios in \S{}C.2. These are finite exclusions after $p$ is fixed, so Chebotarev applies. In particular $q$ is one modulo $p$ and every $A_i[p]$ is trivial locally over $q$.

Both elliptic curves have full rational $p$-torsion locally at $q$. Their traces there are congruent to two modulo $p$, hence nonzero and, by the Hasse bound, prime to $q$. Thus both reductions are ordinary \cite[Theorem 4.1]{Wat}. Their Frobenius fields are the two distinct imaginary quadratic fields above. Indeed their indicated complex multiplications reduce faithfully and the rational endomorphism algebra of an ordinary elliptic curve over the algebraic closure is the quadratic field generated by Frobenius \cite{TaF}, \cite{Wat}. Hence the two traces differ. Their difference has absolute value at most $4\sqrt q<q$, so the two reduced unit roots are distinct elements of $\mathbb F_q$.

At every place over $q$ use the product of the two ordinary canonical lifts over $\mathbb Z_q$ with product polarization. By the canonical lift property used in \cite[proof of Theorem 9.2.8]{BCGP}, the prime-to-$q$ torsion is preserved by reduction and the connected and \'etale parts of the $q$-divisible group split. Thus its $p$-level matches \textbf{every} original surface symplectically, since both modules are trivial with perfect pairings and the roots of unity are rational. Its cohomological $q$-level consists of two split ordinary planes over the prime field, each of determinant inverse cyclotomic, with the distinct unit characters just obtained. This construction requires no splitting of the original surfaces' unit polynomials at $q$ and no local extension at $q$.

Choose a totally real quadratic $k_1/k$ split over $pq$ and disjoint from the avoidance field enlarged by the residual fields and ordering quadratics, using a fresh ramified place.

We adapt the auxiliary induction in \cite[Lemma 9.2.7]{BCGP} to these local data simultaneously, avoiding any need for a determinant correction after specialization. Write $G=\mathrm{GL}_2(\mathbb F_q)$, $S=\mathrm{SL}_2(\mathbb F_q)$, and $d=\bar\epsilon_q^{-1}$. Over $k_1$ take a faithful right regular linear space for $G$ with the closed fixed loci of all nonidentity elements removed. Call it $U$. On $U/S$ twist Galois descent by right multiplication by a lift of $d(\gamma)^{-1}$, well defined modulo $S$. For a rational point over a field extension and a geometric lift $u$ in $U$, one has

\begin{equation}\label{eq:C.1}\tag{C.1}
\gamma u=u r(\gamma),\qquad
                        \det r(\gamma)=d(\gamma).
\end{equation}
The free action makes $r$ a homomorphism, well defined up to $S$-conjugacy. Conversely every prescribed local $r$ with this determinant gives local points by linear Galois descent for the twisted space and density of points in a nonempty Zariski open of affine space over the infinite local field. The resulting condition is open by finite \'etaleness and local constancy of the finite torsor (one can use the full $G$-torsor over $U/G$).

Geometrically $U$ is a nonempty open in affine space and the free quotient map to $U/S$ is finite \'etale and surjective in characteristic zero. Hence the quotient is smooth and geometrically connected. The determinant twist becomes isomorphic to this quotient after scalar extension to an algebraic closure. Over that closure the restrictions of scalars below are products of the conjugate varieties, preserving both properties.

Take one such variety per surface. Above each $p$-place prescribe on the two opposite places of $k_1$ the two unramified reciprocal pairs of the cohomological $q$-level of $A_i$. They split over $\mathbb F_q$ by our choice of $q$, with multiplier inverse cyclotomic. Each pair spans a symplectic plane by distinctness and the multiplier pairing. Above each $q$-place prescribe instead the two split planes of the fixed canonical product, one on each side. Symplectic bases may be chosen separately at every place. At infinity prescribe eigenvalues $1,-1$. At an additional split place away from $pq$ prescribe different projective Frobenius orders on the two sides, for instance identity and a nontrivial unipotent at residue size one modulo $q$. Finally force surjectivity by prescribing a representative of every conjugacy class of $G$ at further split places, using the corresponding determinant residue. These places exist by Chebotarev since $k_1$ is completely split at $q$ in the rational-prime sense and hence disjoint from the rational cyclotomic field of conductor $q$. A proper subgroup cannot meet every class by the derangement argument on its cosets.

Apply \cite[Proposition 3.1.1]{BLGGT} to the product of the restrictions of scalars to $k$. The varieties are smooth geometrically connected and the local fields used are the original completions. Obtain a totally real Galois field $k'/k$ split at the prescribed places, avoiding also $k_1$ and the enlarged avoidance field jointly. Over $k_1k'$ each $r_i$ has full image with the specified determinant, hence special linear image on the cyclotomic kernel. Its conjugate is projectively distinct. Its induction is vast and tidy by \cite[7.5.22]{BCGP}. These properties persist on further disjoint fields by including the induced residual fields in the avoidance list.

Now take the product of the polarized level-$pq$ varieties of \cite[9.2.8]{BCGP} over $k'$. After extending scalars and choosing symplectic bases, each factor is the full symplectic level-$pq$ space with fixed pairings \cite[proof of Theorem 9.2.8, p. 464]{BCGP}. In particular the two levels combine by the Chinese remainder theorem. Its complex uniformization is the quotient of the connected Siegel upper half-space of genus two by the principal congruence group of level $pq$, which acts freely at this level. This gives smoothness and geometric connectedness of each factor and hence of their product. At $p$ use the local principally polarized isogeny representative of $A_i$ and at $q$ the fixed canonical product just constructed. These points realize both levels and have good distinguished ordinary reduction. At infinity use the two complementary Lagrangians of complex conjugation. Apply \cite[3.1.1]{BLGGT} with lower field $k$ and initial field $k'$ to the product, with splitting at $pq$, total reality and the enlarged avoidance above. This gives a totally real $B/k$ Galois with auxiliary surfaces $B_i/B$ as in that proof. Their $p$ residuals agree with the original ones and their $q$ residuals with the induced ones.

\needspace{4\baselineskip}
\subsection{Simultaneous residual modularity}\label{subsec:C.2}
Put $C=Bk_1$. We need one further totally real extension $B'/B$ Galois over $k$, disjoint from the indicated finite data over $B$, completely split over $pq$, on which \textbf{all} $r_i$ over $CB'$ have weight-zero ordinary cuspidal lifts of trivial central character unramified above $pq$. We give a direct construction that allows all the local conditions to be imposed at once.

Take $J_0:y^2=x^3-x$ over the rationals and a sufficiently large prime $l$ different from $p,q$, split in $\mathbb Q(i)$ and the normal closure of $C$. The curve is good ordinary at $q,l$. Its residual $l$ representation remains absolutely irreducible on $G_{C(\zeta_l)}$. Over $C(i)$ the two CM idempotents split $J_0[l]$ into lines. At a place above $l$ the completion is $\mathbb Q_l$. By ordinary reduction the inertia characters on the two lines are cyclotomic and trivial, with the full mod-$l$ cyclotomic image. Conjugating by the involution over $C$ interchanges the two CM lines, giving the other diagonal subgroup. Products of these inertia elements therefore give the norm-one diagonal subgroup on the cyclotomic kernel. Its characters on the two lines are distinct since $l>3$. For cohomology both characters are inverted. Also $i\notin C(\zeta_l)$ since $l$ splits in $C$ and the cyclotomic extension is totally ramified there, whereas $C(i)/C$ is unramified there. An exchanging element interchanges the two lines.

Over $C$ take the modular curves parametrizing elliptic curves $J_i$ with symplectic identifications of their $q$-torsion with $r_i^\vee$ and their $l$-torsion with $J_0[l]$. The two pairings are fixed using the determinants. These are smooth geometrically connected forms of the open full-level modular curve with fixed Weil pairing, by the Chinese remainder theorem and the connected upper half-plane description. At infinity the identifications exist by the two real eigenspaces. At all places over $p,q,l$ obtain points after a finite local Galois extension by taking $J_0$ and trivializing the finite modules, imposing the open conditions of good ordinary reduction at $q,l$.

Here are the exact two fields used to impose splitting. By BLGGT Lemma A.2.1 over $B$ choose a solvable Galois totally real $U/B$ with local completions sufficiently large at $p,q,l$ for \textbf{all} these points, and disjoint from the finite avoidance data including $C$, all residual fields, $J_0[l]$ and roots of unity of orders $l,q$. Use the compositum of the finite local Galois closures over each $B_v$ and trivial extensions at infinity. Take restriction of scalars from $CU$ to $B$ of the product of the modular curves over $CU$. At the specified places the resulting variety has points over $B_v$ with the open conditions on all the factors. Apply \cite[Proposition 3.1.1]{BLGGT} over $B$ with lower field $k$, trivial local extensions at $p,q,l,\infty$ and avoidance enlarged once more by $U$. This yields $B'$ as required for the fields, and curves over $UCB'$. The two fields

\begin{equation}\label{eq:C.2}\tag{C.2}
V=CB',\qquad W=UV
\end{equation}
are totally real, $W/V$ solvable Galois. The residual images used at $q,l$, including on the respective cyclotomic kernels, are unchanged. No nonsolvable extension of an automorphic form has been taken.

For clarity we detail the lifting down to $V$.

\begin{itemize}[leftmargin=*,itemsep=2pt]
\item Over $W$ the $J_i$ are modular by \cite[Theorem 4.2.1]{BLGGT} at $l$ using the CM seed $J_0$. The latter is modular by quadratic induction. The two lifts are crystalline ordinary of weights zero and one, hence potentially diagonalizable. In using the CM formulation pass to a totally imaginary quadratic over $W$ disjoint from the compositum of $W(i)$ with the residual and cyclotomic fields over $W$, split at the coefficient primes, and descend by \cite[Lemma 2.2.2]{BLGGT}. In particular the two CM lines of the seed remain exchanged, so its quadratic induction stays cuspidal. The polarizations are the alternating determinant pairings of totally odd multiplier. The residual restrictions remain irreducible, the dimension bound is at most two and $l>7$. The same argument applies in the next use at $q$. The compatible systems of the curves now match their Hilbert forms also at $q$ by good trace comparison and semisimplicity.
\item Apply \cite[Theorem 2.2]{AKT} to $r_i|_{G_V}$ with determinant lift $\epsilon_q^{-1}$. In their convention the determinant times cyclotomic must have finite order, here one. The residual is of S-type by total oddness and absolute irreducibility. It stays absolutely irreducible on the cyclotomic kernel by the special linear image. Since $q>7$ the prime-five exception is absent. It is reducible locally at every $q$-place, as required for the ordinary option. Obtain a finitely ramified weight-zero lift potentially crystalline and ordinary there. Over $W$ its residual agrees with the cohomology of $J_i$. Both are potentially diagonalizable, the latter good ordinary at $q$. \cite[Theorem 4.2.1]{BLGGT} as above makes this lift automorphic over $W$. Solvable descent by \cite[2.2.2]{BLGGT} gives a Hilbert cusp over $V$ for the lift, still potentially ordinary and nonspecial at $q$ by local compatibility. This use of descent concerns a given characteristic-zero representation.
\item Use \cite[Proposition 3.1.5, Remark 3.1.6 and Corollary 3.1.7]{Gee} in the dual convention of determinant cyclotomic. At $q$ choose a crystalline ordinary component of trivial type, witnessed locally by lifting the two unramified characters in the ordinary pair as inverses and inserting cyclotomic on one. At $p$ take the unramified lift with prescribed determinant, at the other ramified places components through the preceding lift. Use all these places, infinity and all coefficient places in the ramification set. The ordinary hypothesis is supplied by the preceding form, and the coefficient prime splits completely. For the unramified requirement away from $q$ choose $q$ initially also excluding ratios $p^{\pm1}$ between the two residual eigenvalues in each $p$-pair. This removes only finitely many $q$ by the complex Weil bound. Thus trivial type there cannot be special, whose Frobenius ratio would be $p^{\pm1}$. Dualizing back gives exactly the required lifts. The prescribed local lift is needed here because potential good reduction alone does not imply good reduction.
\end{itemize}

\needspace{4\baselineskip}
\subsection{The two switches and descent}\label{subsec:C.3}
Use the final field $H=B'$. Induce each Hilbert cusp from $V/H$ as in \cite[9.2.8]{BCGP}, with their normalization of the weight-two Siegel form. Thus the transfer to $\mathrm{GL}_4$ is the automorphic induction of the Hilbert cusp twisted by the norm of the determinant, with Siegel central character $|\cdot|^2$ in \cite[Theorem 8.4.1]{BCGP}. Its conjugate differs even residually in projective action. The residual induction at $q$ is the prescribed one. Ordinarity at $q$ follows from the split ordinary pairs with distinct residual unit roots. Purity at every place is the Hilbert purity input in that proof. For the surfaces it is \cite[2.8.1]{BCGP}. Thus \cite[8.4.1]{BCGP} applies first at $q$ to $B_i$, then at $p$ to the original surface, using the common $p$ residual, exactly as in the proof of \cite[Theorem 9.2.8]{BCGP}. In particular the second modular realization has all finite parameters. The $p$ residual images stayed unchanged throughout, with complete splitting at $p$. Irreducibility and the other hypotheses of BCGP Lemma 8.3.2 persist on each intermediate with $H/h$ solvable. Apply it and the general-type transfer as in 9.3.1. The archimedean spin parameter is the sum of two weight-two planes by 2.6.1. Removing weight one gives the asserted unitary four. Disjointness over $k$ follows by multiplying the degrees at the successive avoidance steps. This proves Theorem I.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}